\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[letterpaper,margin=1.2in]{geometry}
\usepackage[hidelinks]{hyperref}
\usepackage{etoolbox}
\usepackage{needspace}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}

\makeatletter
\appto\th@plain{\thm@preskip=9.5pt plus 3pt minus 2pt\relax\thm@postskip=\thm@preskip}
\appto\th@plain{\@setpar{\if@newlist\else{\@@par}\nobreak\fi}}
\renewcommand{\section}{\Needspace{6\baselineskip}\@startsection{section}{1}%
  \z@{1.3\linespacing\@plus.7\linespacing}{.65\linespacing}{\normalfont\scshape\centering}}
\makeatother
\newcommand{\keeptogether}{\interlinepenalty=10000\predisplaypenalty=10000\postdisplaypenalty=10000\relax}
\AtBeginEnvironment{theorem}{\keeptogether}
\AtBeginEnvironment{lemma}{\keeptogether}
\AtBeginEnvironment{proposition}{\keeptogether}
\AtBeginEnvironment{corollary}{\keeptogether}

\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\D}{\mathbb D}
\newcommand{\cC}{\mathcal C}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\ii}{\mathrm i}
\newcommand{\Lip}{\mathrm{Lip}}

\hypersetup{pdftitle={Sharp lower estimates of operator moduli of continuity},pdfauthor={David Turturean}}

\begin{document}

\title[Sharp lower estimates of operator moduli of continuity]{Sharp lower estimates\\ of operator moduli of continuity}
\author{David Turturean}
\email{davidturturean@gmail.com}

\begin{abstract}
Aleksandrov and Peller proved that every function $f$ on the real line with $\abs f\le1$ and Lipschitz constant
at most $1$ satisfies $\norm{f(X)-f(Y)}\le\mathrm{const}\,\delta\,(1+\log(1/\delta))$ for bounded self-adjoint operators
$X$, $Y$ with $\norm{X-Y}\le\delta\le1$. They stated as an open question whether the factor $1+\log(1/\delta)$ can be
replaced by a power of it with an exponent less than $1$. We prove that it cannot: there are a function $f$ of this
kind and a number $c>0$ such that for every $\delta\in(0,1]$ some real symmetric matrices $X$, $Y$ satisfy
$\norm{X-Y}\le\delta$ and $\norm{f(X)-f(Y)}\ge c\,\delta\,(1+\log(1/\delta))$. The function is a variant, on a Cantor
set, of an example of Farforovskaya. We prove also that the estimate
$\norm{f(X)-f(Y)}\le\mathrm{const}\,\delta\int_\delta^\infty\omega(t)\,t^{-2}\,dt$ of Aleksandrov and Peller, for
functions $f$ with modulus of continuity $\omega$ and $\norm{X-Y}\le\delta$, is sharp for every $\omega$, and that the
estimate $\norm{p(U)-p(V)}\le\mathrm{const}\,(1+\log n)\max_{\abs z=1}\abs{p'(z)}\,\norm{U-V}$ for
polynomials~$p$ of degree $n$ and unitary operators $U$, $V$, which follows from a theorem of Peller, is sharp for
every $n$.
\end{abstract}

\maketitle

\section*{AI disclosure}

The theorems of this paper and their proofs were obtained using \mbox{GPT-6.3-Astra}. The text was written by
Claude Fable~5.2, which also added Corollary~\ref{cor:holder}, part~(a) of Theorem~\ref{thm:real}, the proof of
Proposition~\ref{prop:ordered}, the explicit constants and ranges in the statements, and the comparisons with the work
of Farforovskaya and with further results of Aleksandrov and Peller. David Turturean is responsible for the paper.

\linespread{1.08}\selectfont

\section{Introduction}\label{sec:intro}

Let $f$ be a continuous function on the real line $\R$. For a bounded self-adjoint operator $X$ on a Hilbert space,
$f(X)$ is defined by the functional calculus, and $\norm\cdot$ is the operator norm. Aleksandrov and
Peller~\cite[Section~8]{AP2} define the \emph{operator modulus of continuity} of $f$ for $\delta>0$ by
\begin{equation}\label{eq:Omega}
 \Omega_f(\delta)=\sup\bigl\{\norm{f(X)-f(Y)}:\ X,\,Y\text{ bounded and self-adjoint},\ \norm{X-Y}\le\delta\bigr\}.
\end{equation}
It dominates the modulus of continuity $\omega_f(\delta)=\sup\{\abs{f(x)-f(y)}:\abs{x-y}\le\delta\}$ of the function
itself.

We write $\norm f_{L^\infty}=\sup\abs f$ and $\norm f_{\Lip}=\sup_{x\ne y}\abs{f(x)-f(y)}/\abs{x-y}$.

Farforovskaya~\cite{F68} proved that a Lipschitz function need not be operator Lipschitz: there is a Lipschitz
function $f$ for which no number $C$ satisfies $\Omega_f(\delta)\le C\,\delta$ for all $\delta>0$; see
\cite[Section~1]{AP3}.

Aleksandrov and Peller~\cite{AP1,AP2} proved that the loss, the factor by which
$\norm{f(X)-f(Y)}$ can exceed $\norm f_{\Lip}\norm{X-Y}$, is at most a logarithm: if $\norm f_{L^\infty}\le1$ and
$\norm f_{\Lip}\le1$, then
\begin{equation}\label{eq:AP}
 \Omega_f(\delta)\le\mathrm{const}\;\delta\Bigl(1+\log\frac1\delta\Bigr),\qquad0<\delta\le1 .
\end{equation}

Here and below, $\log$ is the natural logarithm, and $\mathrm{const}$ stands for a positive absolute constant, which
need not be the same in different formulas.

About \eqref{eq:AP}, Aleksandrov and Peller write in \cite[Section~9]{AP3}:

\begin{quote}
It is still unknown whether this estimate is sharp. In particular, the question whether one can replace the factor
$\bigl(1+\log\frac1\delta\bigr)$ on the right-hand side with $\bigl(1+\log\frac1\delta\bigr)^s$ for some $s<1$ is still
open.
\end{quote}

They proved in \cite[Theorem~9.9]{AP3} that $s$ must be at least $\frac12$: there is a function $f$ of class $C^\infty$
with $\norm f_{L^\infty}\le1$, $\norm{f'}_{L^\infty}\le1$ and $\Omega_f(\delta)\ge\mathrm{const}\,\delta\sqrt{\log(2/\delta)}$ for
$0<\delta\le1$. Theorem~\ref{thm:main} below shows that the estimate \eqref{eq:AP} is sharp, so that no exponent $s<1$ is possible.

Aleksandrov and Peller observe, after the definition of $\Omega_f$ in \cite[Section~8]{AP2}, that the supremum in
\eqref{eq:Omega} does not change if it is taken over unitarily equivalent pairs only. The pairs of matrices in the
theorems below are unitarily equivalent, and they are explicit.

We call two square matrices $X$ and $Y$
\emph{conjugate} if $Y=WXW^*$ for a real orthogonal matrix $W$.

\begin{theorem}\label{thm:main}
There are a real continuous function $f$ on $\R$ and a number $c>0$ with the following properties. The function $f$
vanishes outside $[0,1]$, and $\norm f_{L^\infty}\le1$, $\norm f_{\Lip}\le1$. For every $\delta\in(0,1]$ there are
conjugate real symmetric matrices $X$ and $Y$ with all eigenvalues in $[0,\frac17]$ such that
\[
 \norm{X-Y}\le\delta\qquad\text{and}\qquad\norm{f(X)-f(Y)}\ge c\,\delta\Bigl(1+\log\frac1\delta\Bigr).
\]
\end{theorem}

On the Cantor set of the numbers $\sum_{j\ge1}8^{-j}\iota_j$ with digits
$\iota_j\in\{0,1\}$, a subset of $[0,\frac17]$, the function $f$ takes the values $\frac34\sum_{j\ge1}(-1)^{j+1}8^{-j}\iota_j$, and it
is linear on each interval of the complement inside $[0,1]$. For two points $x$, $x'$ of the Cantor set whose digits
first differ at the index $r$, the divided difference $(f(x)-f(x'))/(x-x')$ has the sign $(-1)^{r+1}$ and absolute
value at least $\frac9{16}$.

For $\delta\le\frac1{16}$ the matrices $X$ and $Y$ have the size $2^m$, where
$8^m\le\frac1{2\delta}<8^{m+1}$; the matrix $X$ is diagonal, $Y=e^{\delta K}Xe^{-\delta K}$ with an explicit real
skew-symmetric matrix $K$, and $\norm{X-Y}\ge\frac\delta4$. For $\frac1{16}<\delta\le1$ the pair for
$\delta=\frac1{16}$ is used.

Aleksandrov and Peller estimate operator moduli of continuity from below by Schur multiplier norms of divided
differences on separated sets \cite[Theorem~5.11]{AP3}, \cite[Theorem~10.2]{AP2}; in the proof of
\cite[Theorem~5.11]{AP3} they divide the kernel of an integral operator by the differences of the arguments.

Section~\ref{sec:scheme} contains a matrix with zero diagonal and norm at most $\frac34$, obtained from an alternating sum
of conditional expectations. The $j$th of them averages a vector, indexed by the strings of $m$ digits $0$ and $1$, over
the strings with the same first $j$ digits.

By Lemmas~\ref{lem:A}, \ref{lem:test} and~\ref{lem:cantor}, the entrywise
product of this matrix with the divided differences of $f$ at the $2^m$ eigenvalues of $X$ has norm at least
$\frac9{64}\,m$. With this matrix as the kernel, the two theorems of Aleksandrov and Peller give
$\Omega_f(\delta)\ge\mathrm{const}\,\delta\,(1+\log\frac1\delta)$ for $0<\delta\le1$.

The matrix $K$ has the entries of
the same matrix divided by the differences of the eigenvalues of $X$, and Proposition~\ref{prop:pairs} proves the lower
estimate directly for the pair $X$, $Y$. The function $f$, the matrix of Section~\ref{sec:scheme} and the explicit pairs with their
constants are what Theorem~\ref{thm:main} adds to the two theorems.

The function $f$ is a variant of an example of Farforovskaya~\cite{F72}. For $N=2^m$ she takes $N$ points
$\lambda_1<\dots<\lambda_N$ on the line whose gaps $\lambda_{s+1}-\lambda_s$ are of the order $N^{3(\mu+1)}$, where
$2^\mu$ is the highest power of $2$ that divides $s$, and the piecewise linear function $f_N$ with the slope $(-1)^{\mu+1}$
on this gap. The divided difference of $f_N$ at two of the points is close to its slope on the largest gap
between them, so the divided differences change their sign from each of the $m$ scales $N^{3(\mu+1)}$ to the next.

For the diagonal
matrix $X$ of these points and the $N\times N$ matrix $T_N$ with all entries $1$ she proves that, for $m\ge9$ and all
sufficiently small $\varepsilon>0$, the trace norm of $f_N(X+\varepsilon T_N)-f_N(X)$ is at least $\frac\varepsilon3\log_2N$
times the trace norm of $T_N$.

In the example of Farforovskaya the function depends on $N$, because the ratio of the scales is $N^3$. When her points
are brought into an interval of length $1$, the smallest distance between two of them is of the order $N^{3-3m}=2^{-3m(m-1)}$, so
the number $m$ of scales is of the order of the square root of the logarithm of the reciprocal of this distance. In
Theorem~\ref{thm:main} the ratio is $8$ at all scales, one function serves all $\delta$, and for $\delta\le\frac1{16}$
the number $m$ of scales is of the order $\log(1/\delta)$.

Farforovskaya's proof replaces the matrix of the
divided differences by a matrix of signs, entry by entry, and the ratio $N^3$ makes the error small. We test the
divided differences against an alternating sum $A$ of conditional expectations instead (Lemma~\ref{lem:test}). For
$m\ge2$ the unitary factor in the polar decomposition of her matrix of signs is $I-2A$ for odd $m$ and $I+2A$ for even $m$; see
Section~\ref{sec:scheme}.

In the operator norm, Farforovskaya~\cite[Theorems~3 and~$3'$]{F76} stated two lower estimates for the supremum of
$\norm{f(X)-f(Y)}$ over all functions $f$ with $\norm f_{\Lip}\le1$, and sketched their proofs. For $N=2^m$ there are self-adjoint operators $X\ne Y$ on a space of dimension $N$ for
which this supremum is at least
\[
 \tfrac12\sqrt{\log_2N}\;\norm{X-Y} ;
\]
the base $2$ is that of her sketch. By a change of scale she obtains pairs with spectra in $[0,1]$ and $\norm{X-Y}$
arbitrarily small for which the supremum is at least
\[
 \frac1{2\sqrt3}\,\sqrt{\log\log\frac1{\norm{X-Y}}}\;\norm{X-Y} .
\]

In terms of the dimension $N$ of the space, the loss has the exact order $\log N$. Aleksandrov and
Peller~\cite[Theorem~11.4]{AP3} proved that
$\norm{f(X)-f(Y)}\le\mathrm{const}\,(1+\log N)\,\norm f_{\Lip}\,\norm{X-Y}$ for self-adjoint operators on a space of
dimension $N$. In the remark after this theorem they state that the function $x\mapsto\abs x$ attains this
order, and that this follows from the commutator inequality \cite[(11.2)]{AP3}. For that inequality they refer to
Davies~\cite{Davies}, to McIntosh~\cite{McIntosh}, and to results of Matsaev and Gohberg.

For self-adjoint operators $X$, $Y$ with spectra in an interval $[a,b]$ and a Lipschitz function $f$,
Farforovskaya~\cite[Theorem~2]{F76} proved that
\[
 \norm{f(X)-f(Y)}\le\mathrm{const}\;\norm f_{\Lip}\Bigl(\log\frac{b-a}{\norm{X-Y}}+2\Bigr)^2\norm{X-Y} .
\]
Aleksandrov and Peller~\cite[Corollary~7.5]{AP2} removed the square: they proved that
\[
 \norm{f(X)-f(Y)}\le\mathrm{const}\;\norm f_{\Lip}\,\log\Bigl(\frac{b-a}{\norm{X-Y}}+1\Bigr)\,\norm{X-Y} .
\]

By Theorem~\ref{thm:main} this estimate is sharp up to the value of the constant, already for the interval
$[0,\frac17]$ and a single function $f$: the matrices of the theorem satisfy
\[
 \norm{f(X)-f(Y)}\ge c\,\norm{X-Y}\,\Bigl(1+\log\frac1{\norm{X-Y}}\Bigr),
\]
because $0<\norm{X-Y}\le\delta$ and the function $t\mapsto t\,(1+\log\frac1t)$ increases on $(0,1]$.

For the function $x\mapsto\abs x$ the loss is an iterated logarithm: Aleksandrov and
Peller~\cite[Theorems~6.5 and~6.6]{AP3} proved that
\[
 \bigl\|\,\abs X-\abs Y\,\bigr\|\le\mathrm{const}\;\norm{X-Y}\,\log\Bigl(2+\log\frac{\norm X+\norm Y}{\norm{X-Y}}\Bigr)
\]
for bounded self-adjoint operators $X$, $Y$, and that this estimate is sharp. This estimate is in terms of the quotient
$(\norm X+\norm Y)/\norm{X-Y}$. In terms of the dimension $N$, the same function attains the order
$\log N$ by the remark after \cite[Theorem~11.4]{AP3}.

Aleksandrov and Peller also proved an estimate in terms of the spectrum of $X$ \cite[Corollary~11.6]{AP3}: if the
spectrum of $X$ lies in a compact set $\mathfrak F$, then
\[
 \norm{f(X)-f(Y)}\le\mathrm{const}\,\bigl(1+K_\varepsilon(\mathfrak F)\bigr)\,\norm f_{\Lip}\,\norm{X-Y},\qquad\varepsilon=\norm{X-Y} .
\]
Here the $\varepsilon$-entropy $K_\varepsilon(\mathfrak F)$ is the logarithm of the smallest number of points of a
subset of $\R$ that is an $\varepsilon$-net of $\mathfrak F$.

For $\delta\le\frac1{16}$ the matrices $X$ and $Y$ of
Theorem~\ref{thm:main} have the same $2^m$ eigenvalues. The set $\mathfrak F$ of these eigenvalues has $2^m$ points, so
$K_\varepsilon(\mathfrak F)\le m\log2$ for every $\varepsilon>0$, and the proof of Theorem~\ref{thm:main} gives
$\norm{f(X)-f(Y)}\ge\frac9{128}\,m\,\norm{X-Y}$. So the right side of the estimate of \cite[Corollary~11.6]{AP3} is at most
$\mathrm{const}\,(1+m\log2)\,\norm{X-Y}$ for these pairs, and they attain the estimate up to a constant factor, for
every $m\ge1$ and with one function $f$. The pairs of the remark after \cite[Theorem~11.4]{AP3} attain it in the same
way with the function $x\mapsto\abs x$, because an operator on a space of dimension $N$ has at most $N$ points in its
spectrum.

The function of Theorem~\ref{thm:main} can be replaced by a function of class $C^\infty$ if the interval that
contains the eigenvalues is allowed to depend on $\delta$.

\begin{theorem}\label{thm:smooth}
There are a real function $F$ of class $C^\infty$ on $\R$ with $\norm F_{L^\infty}\le1$ and $\norm{F'}_{L^\infty}\le1$, and
a number $c>0$, such that for every $\delta\in(0,1]$ there are conjugate real symmetric matrices $X$ and $Y$ with
\[
 \norm{X-Y}\le\delta\qquad\text{and}\qquad\norm{F(X)-F(Y)}\ge c\,\delta\Bigl(1+\log\frac1\delta\Bigr).
\]
\end{theorem}

Theorem~\ref{thm:smooth} has the logarithm where \cite[Theorem~9.9]{AP3} has its square root.

The eigenvalues of
$X$ and $Y$ lie in an interval of length $\frac17$ whose position depends on $\delta$, and this dependence is necessary. For self-adjoint operators with
spectra in a fixed bounded interval, a function $F$ of class $C^\infty$ satisfies
$\norm{F(X)-F(Y)}\le C\,\norm{X-Y}$ with a number $C$ that depends on $F$ and on the interval. This is classical. To prove it,
multiply $F$ by a function of class $C^\infty$ with compact support that equals $1$ on the interval, and apply the
estimate stated at the beginning of the proof of Theorem~\ref{thm:real}(a).

Theorems~\ref{thm:main} and~\ref{thm:smooth} are proved in
Section~\ref{sec:cantor}, with $c=\frac9{2048}$ in Theorem~\ref{thm:main} and $c=\frac1{240}$ in Theorem~\ref{thm:smooth}.

For $0<\alpha<1$ let $\norm f_{\Lambda_\alpha}=\sup_{x\ne y}\abs{f(x)-f(y)}/\abs{x-y}^\alpha$. Aleksandrov and
Peller~\cite[Theorem~4.1]{AP2} proved that $\Omega_f(\delta)\le c_\alpha\norm f_{\Lambda_\alpha}\delta^\alpha$ for all
$\delta>0$, where the best constant satisfies $c_\alpha\le\mathrm{const}\,(1-\alpha)^{-1}$; the estimate is displayed
with this bound in \cite[(8.6)]{AP3}.

In the proof of \cite[Theorem~7.1]{AP4} they deduced from
\cite[Theorem~9.9]{AP3} that $c_\alpha$ is at least $\mathrm{const}\,(1-\alpha)^{-1/2}$. The same deduction from Theorem~\ref{thm:main} gives the exact order $(1-\alpha)^{-1}$ of $c_\alpha$.

\begin{corollary}\label{cor:holder}
Let $f$ be the function of Theorem~\ref{thm:main}. Then $\norm f_{\Lambda_\alpha}\le1$ for every $\alpha\in(0,1)$.
There is a number $c'>0$ such that both of the following assertions hold for every $\alpha\in(0,1)$.

\textup{(a)} There are conjugate real symmetric matrices $X\ne Y$, depending on $\alpha$, with
\begin{equation}\label{eq:holder}
 \norm{f(X)-f(Y)}\ge\frac{c'}{1-\alpha}\,\norm{X-Y}^\alpha .
\end{equation}

\textup{(b)} There is a real function $F_\alpha$ of class $C^\infty$ on $\R$ with
\[
 \norm{F_\alpha}_{\Lambda_\alpha}\le1\qquad\text{and}\qquad
 \Omega_{F_\alpha}(\delta)\ge\frac{c'}{1-\alpha}\,\delta^\alpha\quad\text{for all }\delta>0 .
\]
\end{corollary}

In part~(a) the same function serves all $\alpha$, and the pair that the proof chooses satisfies
$\norm{X-Y}\le e^{-1/(1-\alpha)}$. In part~(b) the function depends on $\alpha$, and the lower estimate for
$\Omega_{F_\alpha}$ holds for all $\delta$. Corollary~\ref{cor:holder} is proved in Section~\ref{sec:moduli}, with $c'=\frac1{3100}$.

Theorem~7.1 of \cite{AP4} is stated for normal operators and functions on the plane. There $\mathfrak h_\alpha$ is the
best constant in the inequality
$\norm{f(N_1)-f(N_2)}\le\mathfrak h_\alpha\,\norm f_{\Lambda_\alpha}\norm{N_1-N_2}^\alpha$ for bounded normal operators
$N_1$, $N_2$ and functions $f$ of the H\"older class of order $\alpha$ on the plane, and the upper estimate
$\mathfrak h_\alpha\le\mathrm{const}\,(1-\alpha)^{-1}$ is due to Aleksandrov, Peller, Potapov and Sukochev~\cite[Theorem~8.1]{APPS}.

A function on the line, regarded as a function on the plane that depends on the real part only,
has the same H\"older norm, and self-adjoint operators are normal. So Corollary~\ref{cor:holder} gives
$\mathfrak h_\alpha\ge c'(1-\alpha)^{-1}$, and $\mathfrak h_\alpha$ has the exact order $(1-\alpha)^{-1}$.

A \emph{modulus of continuity} is a continuous nondecreasing function $\omega\colon[0,\infty)\to[0,\infty)$ with
\begin{equation}\label{eq:modulus}
 \omega(0)=0\qquad\text{and}\qquad\omega(t+t')\le\omega(t)+\omega(t')\quad\text{for all }t,t'\ge0 .
\end{equation}
For such $\omega$ let
\begin{equation}\label{eq:omegastar}
 \omega_*(\delta)=\delta\int_\delta^\infty\frac{\omega(t)}{t^2}\,dt\qquad(\delta>0),
\end{equation}
a number in $[0,\infty]$.

Aleksandrov and Peller announced in \cite{AP1} and proved in \cite[Theorem~7.1]{AP2} that
\[
 \Omega_f(\delta)\le\mathrm{const}\;\omega_*(\delta)\qquad(\delta>0)
\]
for every continuous function $f$ on $\R$ with $\abs{f(x)-f(y)}\le\omega(\abs{x-y})$ for all $x$, $y$, where the
constant does not depend on $\omega$. The estimate \eqref{eq:AP} is the case $\omega(t)=\min(t,2)$, and the estimate
$c_\alpha\le\mathrm{const}\,(1-\alpha)^{-1}$ is the case $\omega(t)=t^\alpha$.

In \cite[Section~1]{AP3}, where the inequality with $\omega_*$ has the number (1.1), Aleksandrov and Peller write that it
is still unknown whether it is sharp. Theorems~\ref{thm:modulus} and~\ref{thm:smoothmod} below show that this inequality is sharp for every modulus of
continuity. Theorem~\ref{thm:modulus} is for the moduli that are constant on $[1,\infty)$, and it gives one function with
compact support and a pair of matrices for every $\delta\le1$. Theorem~\ref{thm:smoothmod} is for all moduli and all
$\delta>0$, with a function of class $C^\infty$ and a supremum over pairs.

\begin{theorem}\label{thm:modulus}
There is a number $c>0$ with the following property. Let $\omega$ be a modulus of continuity with $\omega(t)=\omega(1)$
for all $t\ge1$. Then there is a real continuous function $f$ on $\R$ that vanishes outside $(-1,4)$, with
\[
 \abs{f(x)-f(y)}\le\omega(\abs{x-y})\quad\text{for all }x,y\in\R,\qquad\norm f_{L^\infty}\le\tfrac12\,\omega(1),
\]
such that for every $\delta\in(0,1]$ there are conjugate real symmetric matrices $X$ and $Y$ with all eigenvalues in
$[0,3]$, $\norm{X-Y}\le\delta$ and $\norm{f(X)-f(Y)}\ge c\,\omega_*(\delta)$.
\end{theorem}

\begin{theorem}\label{thm:smoothmod}
Let $c$ be the number of Theorem~\ref{thm:modulus}, and let $\omega$ be a modulus of continuity. Then there is a real
function $F$ of class $C^\infty$ on $\R$ such that $\frac12\,\omega(t)\le\omega_F(t)\le\omega(t)$ for all $t>0$ and
\begin{equation}\label{eq:smoothmod}
 \sup_{X,\,Y}\,\norm{F(X)-F(Y)}\ge c\,\omega_*(\delta)\qquad\text{for every }\delta>0,
\end{equation}
where the supremum is taken over all pairs of conjugate real symmetric matrices $X$, $Y$ with $\norm{X-Y}\le\delta$. If
$\omega$ is bounded, then $\norm F_{L^\infty}\le\frac12\sup\omega$.
\end{theorem}

If $\omega_*(\delta)=\infty$, then \eqref{eq:smoothmod} says that the supremum is infinite. The function $F$ of
Theorem~\ref{thm:smoothmod} is a sum of functions of class $C^\infty$ whose supports are pairwise disjoint and move to
infinity; its derivative is unbounded if $\omega(t)/t$ is unbounded, because
$\frac12\,\omega(t)\le\omega_F(t)\le t\,\sup\abs{F'}$.

For $\omega(t)=\min(t,1)$
we have $\omega_*(\delta)=\delta\,(1+\log\frac1\delta)$ for $0<\delta\le1$, and Theorem~\ref{thm:modulus} is a version
of Theorem~\ref{thm:main} with other constants and intervals.

In Theorems~\ref{thm:main}, \ref{thm:smooth}, \ref{thm:modulus} and \ref{thm:smoothmod} the lower estimates also hold, with
$\frac c2$ in place of $c$, for pairs of real symmetric matrices $X$, $Z$ with $X\le Z\le X+\delta I$, where $X\le Z$
means that $Z-X$ is positive semidefinite; we call such a pair \emph{ordered}. Such pairs satisfy $\norm{X-Z}\le\delta$, so the estimates for them are lower estimates for a
supremum over fewer pairs than in \eqref{eq:Omega}.

Proposition~\ref{prop:ordered} obtains such a pair from every pair
$X$, $Y$ with $\norm{X-Y}\le\delta$. An ordered pair with $X\ne Z$ is not conjugate, and its eigenvalues lie within
$\delta$ of an interval that contains the eigenvalues of the pair from which it is obtained; the reasons are at the end
of Section~\ref{sec:moduli}.

Theorems~\ref{thm:modulus} and~\ref{thm:smoothmod} are proved in
Section~\ref{sec:moduli}, with $c=\frac1{3100}$, and Proposition~\ref{prop:ordered} is proved there as well.

Let $\T$ be the unit circle and $\D$ the open unit disc. For a continuous function $h$ on $\T$ and a unitary operator
$U$, $h(U)$ is defined by the functional calculus, and the operator modulus of continuity of $h$ is
\[
 \Omega_{h,\T}(\delta)=\sup\bigl\{\norm{h(U)-h(V)}:\ U,\,V\text{ unitary},\ \norm{U-V}\le\delta\bigr\},\qquad\delta>0 .
\]

Aleksandrov and Peller~\cite[Theorem~5.5]{AP2} proved that
$\Omega_{h,\T}(\delta)\le\mathrm{const}\,\delta\,\bigl(2+\log_2\frac1\delta\bigr)$ for $0<\delta\le1$ and all functions $h$
with $\abs{h(\zeta)-h(\xi)}\le\abs{\zeta-\xi}$ on $\T$; their theorem is stated for the larger Zygmund class, which is
defined by second differences.

For every $n\ge1$, Aleksandrov and Peller~\cite[Lemma~9.5 and Section~10]{AP3} show that there is a polynomial $p$ of
degree $n$ in $z$ with $\max_\T\abs{p'}=1$ for which the supremum of $\norm{p(U)-p(V)}/\norm{U-V}$ over all unitary $U\ne V$ is at
least $\mathrm{const}\,\sqrt{\log n}$. In terms of Schur multipliers this is their inequality \cite[(9.6)]{AP3}: for
every $n\ge1$ there is a polynomial $p$ of degree $n$ with
\[
 \Bigl\|\frac{p(e^{\ii x})-p(e^{\ii y})}{e^{\ii x}-e^{\ii y}}\Bigr\|_{\mathfrak M_{[0,2\pi],[0,2\pi]}}
 \ge\mathrm{const}\,\sqrt{\log n}\;\max_\T\abs{p'} .
\]

The norm on the left is defined as follows. For two regular positive Borel measures on $[0,2\pi]$, a square
integrable kernel defines an integral operator between the two $L^2$ spaces. The norm is the smallest $C$ in
$[0,\infty]$ such that, for all pairs of measures and all such kernels $k$, the integral operator whose kernel is the
product of $k$ and the function inside the norm has norm at most $C$ times the norm of the integral operator with the
kernel $k$.

After (9.6) Aleksandrov and Peller write in \cite[Section~9]{AP3}: ``We do not know whether Theorem~9.9 can be improved. It would
certainly be natural to try to improve (9.6).'' Theorem~\ref{thm:poly} below replaces $\sqrt{\log n}$ by $\log n$ in
both statements, and for the supremum over unitary operators $\log n$ is the exact order. The order
of its upper estimate, part~(a), is known from a theorem of Peller~\cite{Peller85}, which is stated after
Theorem~\ref{thm:poly}; part~(b) is the lower estimate.

In Theorem~\ref{thm:poly} the \emph{Schur multiplier norm} of a family of complex numbers $D_{\zeta\xi}$, indexed by the
pairs of different points $\zeta$, $\xi$ of a finite set $\Lambda$, is the supremum of the norms of the matrices with
the entries $D_{\zeta\xi}T_{\zeta\xi}$ for $\zeta\ne\xi$ and zero diagonal, over all matrices $T$ with zero diagonal and
$\norm T\le1$. It is at most the usual Schur multiplier norm of the family completed by any values on the diagonal.

As in
Theorem~\ref{thm:main}, conjugate unitary matrices are unitary matrices $U$ and $V=WUW^*$ with a real orthogonal matrix
$W$.

\begin{theorem}\label{thm:poly}
\textup{(a)} Let $n\ge1$, and let $p$ be a polynomial of degree at most $n$. For all unitary operators $U$ and $V$ on a
Hilbert space,
\begin{equation}\label{eq:polyupper}
 \norm{p(U)-p(V)}\le\Bigl(1+\frac12\log(2n-1)\Bigr)\max_{\abs z=1}\abs{p'(z)}\;\norm{U-V} .
\end{equation}

\textup{(b)} There is a number $c>0$ such that for every $n\ge2$ there are a polynomial $p$ of degree $n$ with
$\abs p\le1$ and $\abs{p'}\le1$ on the closed unit disc, and conjugate unitary matrices $U\ne V$, with
\begin{equation}\label{eq:polylower}
 \norm{p(U)-p(V)}\ge c\,\log n\;\norm{U-V} .
\end{equation}
For the same polynomial $p$ there is a finite set $\Lambda\subset\T$ such that
\begin{equation}\label{eq:polyschur}
 \text{the Schur multiplier norm of }\Bigl(\frac{p(\zeta)-p(\xi)}{\zeta-\xi}\Bigr)_{\zeta\ne\xi\in\Lambda}\text{ is at least }c\,\log n .
\end{equation}
\end{theorem}

For $n=1$ the factor in \eqref{eq:polyupper} is $1$, and the polynomial $p(z)=z$ gives equality.

For the polynomial $p$ of part~(b), the norm on the left side of \cite[(9.6)]{AP3} is at least the Schur multiplier
norm in \eqref{eq:polyschur}. To see this, take both measures in the definition of the norm on the left equal to the
counting measure of the set of the arguments in
$[0,2\pi)$ of the points of $\Lambda$. Hence (9.6) holds with $\log n$ in place of $\sqrt{\log n}$.

The order $\log n$ of the factor in \eqref{eq:polyupper} is known. Peller~\cite[Theorem~6]{Peller85} proved that functions $h$
of the Besov class $B^1_{\infty1}$ on $\T$ satisfy
\[
 \norm{h(U)-h(V)}\le\mathrm{const}\,\norm h_{B^1_{\infty1}}\norm{U-V}
\]
for all unitary operators $U$ and $V$. For a polynomial $p$ of degree $n$, the norm of $p-p(0)$ in this class is at
most $\mathrm{const}\,(1+\log n)\max_\T\abs{p'}$, because the norm is a sum over the dyadic blocks of the Fourier series, at
most $2+\log_2n$ of them are different from zero, and each contributes at most $\mathrm{const}\,\max_\T\abs{p'}$.
Section~\ref{sec:unitary} contains a direct proof with the factor $1+\frac12\log(2n-1)$.

Aleksandrov and Peller~\cite[Theorem~10.5]{AP3} proved that a trigonometric polynomial $p$ of degree $n\ge1$ satisfies
\[
 \Omega_{p,\T}(\delta)\ge\frac\delta4\,\sup_{U\ne V}\frac{\norm{p(U)-p(V)}}{\norm{U-V}}\qquad\text{for }0<\delta\le\frac1n .
\]
A polynomial of degree $n$ in $z$ is a trigonometric polynomial of degree $n$. So the
polynomials of Theorem~\ref{thm:poly}(b) satisfy $\Omega_{p,\T}(\delta)\ge\frac c4\,\delta\log n$ for
$0<\delta\le\frac1n$.

\begin{theorem}\label{thm:unitary}
There are a function $g$, continuous on the closed unit disc and analytic in $\D$, with $\abs g\le1$ and $\abs{g'}\le1$
in $\D$, and a number $c>0$ such that
\begin{equation}\label{eq:unitary}
 c\,\delta\Bigl(1+\log\frac1\delta\Bigr)\le\Omega_{g,\T}(\delta)\le10\,\delta\Bigl(1+\log\frac1\delta\Bigr),\qquad0<\delta\le1 .
\end{equation}
For every $\delta\in(0,1]$ the lower estimate holds for a pair of conjugate unitary matrices.
\end{theorem}

Up to the value of the constant, the upper estimate in \eqref{eq:unitary} is a case of \cite[Theorem~5.5]{AP2}. Proposition~\ref{prop:upperlip} gives
it with the factor $10$ for all functions that are analytic in $\D$ and have the Lipschitz constant $1$ on the closed
disc.

Theorems~\ref{thm:poly} and~\ref{thm:unitary} are proved in Section~\ref{sec:unitary}, with $c=1/(64\log M)$ in
Theorem~\ref{thm:poly} and $c=1/(32M)$ in Theorem~\ref{thm:unitary}, where $M=10^{24}$; the function $g$ is constructed
in Section~\ref{sec:interp}.

The number $1/M$ is the ratio of a Cantor set on the circle, and the inequality that links $M$ with the second
constant of the construction, the number $1-10^{-6}$, is stated at the beginning of Section~\ref{sec:interp}. For $\delta\le\frac1{2M}$ the proof of
Theorem~\ref{thm:unitary} gives the lower estimate with $1/(64\log M)$ in place of $c$, and the number $1/(32M)$ comes from
the range $\frac1{2M}<\delta\le1$.

For $n\ge M^2$ the polynomial of Theorem~\ref{thm:poly}(b) is
$(\sigma_{n-1}g+n^{-2}z^n)/(1+n^{-1})$, where $\sigma_{n-1}g$ is the Fej\'er mean of order $n-1$ of $g$, and for
$2\le n<M^2$ it is $z^n/n$.

The function $g$ of Theorem~\ref{thm:unitary} has a bounded derivative in $\D$. Aleksandrov and
Peller~\cite[Theorem~10.7]{AP3} constructed, for a given function $\eta$ on $(0,2]$, a function $F$ with a continuous derivative: $F$ and $F'$ are continuous on
the closed disc and analytic in $\D$, and $\Omega_{F,\T}(\delta)\ge\eta(\delta)$ for $0<\delta\le2$.
Theorem~10.7 of \cite{AP3} applies to positive continuous functions $\eta$ on $(0,2]$ such that $\eta(2t)\le C\,\eta(t)$ for some
number $C$, the function $t\mapsto\eta(t)/(t\log\frac4t)$ is nondecreasing, and
$\int_0^2\eta(t)^2\,t^{-3}\log^{-2}\frac4t\,dt<\infty$.

For $\eta(t)=t\log^s\frac4t$ these conditions hold if and
only if $s<\frac12$. Theorem~\ref{thm:rates} replaces these conditions by the single condition
$\eta(\delta)=o\bigl(\delta\log\frac1\delta\bigr)$, which is necessary.

\begin{theorem}\label{thm:rates}
\textup{(a)} Let $F$ and $F'$ be continuous on the closed unit disc and analytic in $\D$. Then
$\Omega_{F,\T}(\delta)=o\bigl(\delta\log\frac1\delta\bigr)$ as $\delta\to0$.

\textup{(b)} Let $\eta\colon(0,2]\to[0,\infty)$ be a continuous function with $\eta(\delta)=o\bigl(\delta\log\frac1\delta\bigr)$
as $\delta\to0$. Then there is a function $F$ such that $F$ and $F'$ are continuous on the closed unit disc and analytic
in $\D$, and $\Omega_{F,\T}(\delta)\ge\eta(\delta)$ for all $\delta\in(0,2]$. There is also such a function with
$\abs F\le1$ and $\abs{F'}\le1$ on the closed disc and $\Omega_{F,\T}(\delta)\ge\eta(\delta)$ for all sufficiently small
$\delta$.
\end{theorem}

Theorem~\ref{thm:real} is the version on the line, for functions with compact support.

\begin{theorem}\label{thm:real}
\textup{(a)} Let $f$ be a function of class $C^1$ on $\R$ with compact support. Then
$\Omega_f(\delta)=o\bigl(\delta\log\frac1\delta\bigr)$ as $\delta\to0$.

\textup{(b)} Let $\eta\colon(0,1]\to[0,\infty)$ be a continuous function with $\eta(\delta)=o\bigl(\delta\log\frac1\delta\bigr)$
as $\delta\to0$. Then there is a real function $f$ of class $C^1$ on $\R$ with compact support such that for every
$\delta\in(0,1]$ there are conjugate real symmetric matrices $X$ and $Y$ with all eigenvalues in $[0,1]$,
$\norm{X-Y}\le\delta$ and $\norm{f(X)-f(Y)}\ge\eta(\delta)$.
\end{theorem}

Parts~(a) of Theorems~\ref{thm:rates} and~\ref{thm:real} follow from the upper estimates of Aleksandrov and Peller, on
the circle in the form of Propositions~\ref{prop:upper} and~\ref{prop:upperlip}, by an approximation of $F$ by polynomials and of $f$ by
smooth functions. By part~(a) of Theorem~\ref{thm:rates} and the lower estimate in \eqref{eq:unitary}, the derivative of the function $g$ of
Theorem~\ref{thm:unitary} has no continuous extension to the closed disc.

Theorems~\ref{thm:rates} and~\ref{thm:real}
are proved in Section~\ref{sec:rates}.

\section{An alternating sum of conditional expectations}\label{sec:scheme}

On vectors indexed by the strings $i\in\{0,1\}^m$, the conditional expectation $P_j$ averages over the strings with the
same first $j$ digits. Up to a sign, the alternating sum $A=P_0-P_1+P_2-\cdots\pm P_{m-1}$ is an orthogonal projection.

Two strings that first differ at the $r$th digit have level $r$. The entries $A_{ik}$ at two strings $i$, $k$ of level
$r$ have the sign $(-1)^{r+1}$, and in each row the absolute values of the entries of level $r$ have a sum between
$\frac14$ and $\frac12$.

Let $X$ be a
diagonal matrix with different real entries $x_i$, and $K$ the skew-symmetric matrix with
$K_{ik}=A_{ik}/(x_k-x_i)$ for $i\ne k$. Off the diagonal, the commutator $[K,X]$ has the entries $A_{ik}$, and
$[K,\varphi(X)]$ has the entries $A_{ik}D_{ik}$ with the divided differences
$D_{ik}=(\varphi(x_i)-\varphi(x_k))/(x_i-x_k)$ of a real function $\varphi$; complex functions enter in
Section~\ref{sec:unitary}.

If each
$D_{ik}$ has the sign of $A_{ik}$ and $\abs{D_{ik}}\ge d$, then the sum of the entries of $[K,\varphi(X)]$ in each row
is at least $md/4$, so the constant vector shows that $\norm{[K,\varphi(X)]}\ge md/4$, while $\norm{[K,X]}\le\frac34$.

If $\abs{x_i-x_k}\ge c_r$ at level $r$, then $\norm K\le\kappa$ with $\kappa=\frac12\sum_r1/c_r$. For
$0<t\le1/(2\kappa)$ the conjugate matrix $Y=e^{tK}Xe^{-tK}$ satisfies $\norm{X-Y}\le t$ and
$\norm{\varphi(X)-\varphi(Y)}\ge\frac t2\norm{[K,\varphi(X)]}$.

Fix an integer $m\ge1$ and put $N=2^m$. The coordinates of $\C^N$ are indexed by the strings $i=(i_1,\dots,i_m)$ in
$\{0,1\}^m$.

For two different strings $i$ and $k$, the \emph{level} $r(i,k)$ is the first index $j$ with $i_j\ne k_j$.
For a fixed string $i$ and $1\le r\le m$ there are $N/2^r$ strings $k$ with $r(i,k)=r$.

For $0\le j\le m$ let $P_j$ be the orthogonal projection of $\C^N$ that replaces each coordinate of a vector by the mean
of the coordinates whose strings have the same first $j$ digits. Then $P_0$ is the projection onto the constant vectors,
$P_m=I$, and $P_0\le P_1\le\dots\le P_m$.

Let $E_0$ be the range of $P_0$, and for $1\le j\le m$ let $E_j$ be the range
of the projection $P_j-P_{j-1}$. The spaces $E_0,\dots,E_m$ are pairwise orthogonal, and their sum is $\C^N$. We put
\begin{equation}\label{eq:A}
 A=\sum_{l=1}^m(-1)^{l+1}P_{l-1}=P_0-P_1+P_2-\dots+(-1)^{m+1}P_{m-1}.
\end{equation}

\begin{lemma}\label{lem:A}
\textup{(a)} The matrix $(-1)^{m+1}A$ is an orthogonal projection.

\textup{(b)} Every diagonal entry of $A$ equals $\gamma=(1-(-2)^m)/(3N)$, and $\tfrac12\le\norm{A-\gamma I}\le\tfrac34$.

\textup{(c)} For two different strings $i$ and $k$ of level $r$,
\begin{equation}\label{eq:Aik}
 A_{ik}=\frac{1-(-2)^r}{3N},\qquad\text{so that}\qquad (-1)^{r+1}A_{ik}=\abs{A_{ik}}\quad\text{and}\quad
 \frac{2^r}{4N}\le\abs{A_{ik}}\le\frac{2^r}{2N}.
\end{equation}
\end{lemma}

\begin{proof}
We prove the parts in the order (a), (c), (b).

(a) On $E_j$ the projection $P_{l-1}$ is the identity if $l-1\ge j$ and is zero otherwise. Hence $A$ acts on $E_j$
as the multiplication by
\[
 \sum_{l=j+1}^{m}(-1)^{l+1}=\begin{cases}0&\text{if $m-j$ is even,}\\(-1)^{m+1}&\text{if $m-j$ is odd.}\end{cases}
\]
So $(-1)^{m+1}A$ is the orthogonal projection onto the sum of the spaces $E_j$ with $m-j$ odd.

(c) The strings that share their first $l-1$ digits with $i$ form a class of $N/2^{l-1}$ elements, and $k$ belongs to this
class exactly when $l\le r$. Hence $(P_{l-1})_{ik}=2^{l-1}/N$ for $l\le r$ and $(P_{l-1})_{ik}=0$ for $l>r$, and
\[
 A_{ik}=\frac1N\sum_{l=1}^r(-1)^{l+1}2^{l-1}=\frac{1-(-2)^r}{3N}.
\]

The sign of this number is $(-1)^{r+1}$, and $\abs{A_{ik}}=(2^r-(-1)^r)/(3N)$. For even $r$ this is less than $2^r/(3N)$,
and it is at least $2^r/(4N)$ because $2^r\ge4$. For odd $r$ it is more than $2^r/(3N)$, and it is at most $2^r/(2N)$
because $2^r\ge2$.

(b) The same computation with $k=i$, where every $l\le m$ counts, gives the diagonal entry
$A_{ii}=(1-(-2)^m)/(3N)$, which is $\gamma$. The sign of $\gamma$ is $(-1)^{m+1}$, so by (a)
\[
 A-\gamma I=(-1)^{m+1}\bigl(\Pi-\abs\gamma I\bigr)
\]
with an orthogonal projection $\Pi$.

The number $\abs\gamma=(2^m-(-1)^m)/(3\cdot2^m)=\frac13\bigl(1-(-\frac12)^m\bigr)$ is largest for $m=1$ and
smallest for $m=2$, so $\frac14\le\abs\gamma\le\frac12$.

By (a), $\Pi=(-1)^{m+1}A$ is the projection onto the sum of the spaces $E_j$
with $m-j$ odd, so its range contains $E_{m-1}$ and its kernel contains $E_m$. The spaces $E_{m-1}$ and $E_m$ are not
zero, so $\Pi\ne0$ and
$\Pi\ne I$. Therefore the norm of $A-\gamma I$ is $\max(\abs\gamma,1-\abs\gamma)=1-\abs\gamma$, which lies in
$[\frac12,\frac34]$.
\end{proof}

\begin{lemma}\label{lem:test}
Let $d_1,\dots,d_m\ge0$, let $\theta$ be a complex number of modulus $1$, and let $D_{ik}$, $i\ne k$, be complex numbers
such that
\begin{equation}\label{eq:signs}
 (-1)^{r+1}\re\bigl(\theta D_{ik}\bigr)\ge d_r\qquad\text{for all strings $i\ne k$ of level $r$.}
\end{equation}
Let $B$ be the $N\times N$ matrix with the entries $B_{ik}=A_{ik}D_{ik}$ for $i\ne k$ and $B_{ii}=0$. Then
\[
 \norm B\ge\frac14\sum_{r=1}^md_r .
\]
\end{lemma}

In Sections~\ref{sec:cantor} and~\ref{sec:moduli}, $\theta=1$ and the numbers $D_{ik}$ are real; the rotation
$\theta$ and complex numbers $D_{ik}$ are used in Section~\ref{sec:unitary}.

\begin{proof}
Let $e$ be the unit vector all of whose coordinates are $N^{-1/2}$. For a fixed string $i$ there are $N/2^r$ strings $k$
of level $r$. By \eqref{eq:Aik} and \eqref{eq:signs},
\[
 \re\bigl(\theta\,\langle Be,e\rangle\bigr)
 =\frac1N\sum_i\sum_{k\ne i}\abs{A_{ik}}\,(-1)^{r(i,k)+1}\re\bigl(\theta D_{ik}\bigr)
 \ge\frac1N\sum_i\sum_{r=1}^m\frac N{2^r}\cdot\frac{2^r}{4N}\,d_r=\frac14\sum_{r=1}^md_r ,
\]
and $\norm B\ge\abs{\langle Be,e\rangle}$.
\end{proof}

The matrix $A$ is related to the matrix of signs in the example of Farforovskaya~\cite{F72}. In our notation her
matrix is the real symmetric matrix $S$ with $S_{ii}=1$ and $S_{ik}=(-1)^{m+r+1}$ for strings $i\ne k$ of level $r$.
The matrix whose $(i,k)$ entry is $1$ if $i$ and $k$ have the same first $j$ digits and $0$ otherwise is $2^{m-j}P_j$,
so
\[
 S=I+\sum_{r=1}^m(-1)^{m+r+1}\bigl(2^{m-r+1}P_{r-1}-2^{m-r}P_r\bigr).
\]

Since $P_l$ is the identity on $E_j$ if $l\ge j$ and is zero otherwise, the substitution $s=m-r$ and the summation of two
geometric progressions show that $S$ acts on $E_j$ as the multiplication by
\[
 1+\sum_{s=1}^{m-j}(-2)^s+\sum_{s=0}^{m-j}(-2)^s\quad(1\le j\le m),\qquad1+\sum_{s=1}^{m}(-2)^s+\sum_{s=0}^{m-1}(-2)^s\quad(j=0),
\]
that is, by
\[
 \frac{2+4(-2)^{m-j}}3\quad(1\le j\le m),\qquad\frac{2+(-2)^m}3\quad(j=0).
\]

For $m\ge2$ the sign of this number is $(-1)^{m-j}$ for every $j$, and $I-2(-1)^{m+1}A$ acts on $E_j$ as the
multiplication by $(-1)^{m-j}$. So $I-2(-1)^{m+1}A$ is the unitary factor in the polar decomposition of $S$, and the
trace norm of $S$ is $\sum_{i,k}S_{ik}\bigl(I-2(-1)^{m+1}A\bigr)_{ik}$.

In this sum the signs $S_{ik}$, $i\ne k$,
are multiplied by the entries of $-2(-1)^{m+1}A$. The proof of Lemma~\ref{lem:test} uses the sum
$\sum_{i\ne k}A_{ik}D_{ik}=N\langle Be,e\rangle$, with the numbers $D_{ik}$ in place of the signs.

Now let $x_i$, $i\in\{0,1\}^m$, be pairwise different real numbers, and let $X$ be the diagonal matrix with the entries
$x_i$. We define a real matrix $K$ by
\begin{equation}\label{eq:K}
 K_{ik}=\frac{A_{ik}}{x_k-x_i}\quad(i\ne k),\qquad K_{ii}=0 .
\end{equation}

The matrix $K$ is skew-symmetric, because $A$ is symmetric. For a complex function $\varphi$ on the set $\{x_i\}$, the
commutator $[K,\varphi(X)]=K\varphi(X)-\varphi(X)K$ has the entries $K_{ik}(\varphi(x_k)-\varphi(x_i))$, that is,
\begin{equation}\label{eq:comm}
 [K,\varphi(X)]_{ik}=A_{ik}\,\frac{\varphi(x_i)-\varphi(x_k)}{x_i-x_k}\quad(i\ne k),\qquad[K,\varphi(X)]_{ii}=0.
\end{equation}
In particular
\begin{equation}\label{eq:commX}
 [K,X]=A-\gamma I .
\end{equation}

The division by $x_k-x_i$ in \eqref{eq:K} turns the entrywise product of $A$ with the divided differences of
$\varphi$ into the commutator \eqref{eq:comm}. Aleksandrov and Peller divide a kernel by the differences of the
arguments in the same way, for kernels of integral operators in place of matrices, in their lower estimates of
operator Lipschitz norms and of commutator moduli of continuity \cite[Lemma~5.2 and Theorem~5.11]{AP3}.

The \emph{commutator modulus of continuity}
$\Omega^\flat_\varphi(\delta)$ of a continuous function $\varphi$ on $\R$ is the supremum of
$\norm{\varphi(X)R-R\varphi(X)}$ over all bounded self-adjoint operators $X$ and all operators $R$ with $\norm R\le1$
and $\norm{XR-RX}\le\delta$ \cite[Section~5]{AP3}.

Theorem~5.11 of \cite{AP3} is stated for two closed sets of real numbers. For a finite set whose
mutual distances are at least $\delta$, taken as both sets, it says that $\Omega^\flat_\varphi(\delta)$ is at least
$\frac\delta2$ times the usual Schur multiplier norm of the divided differences of $\varphi$ on this set, completed by
zeros on the diagonal. This norm is at least the Schur multiplier norm in the sense of Section~\ref{sec:intro}.

By
\cite[Theorem~10.2]{AP2}, restated in this notation in \cite[Section~5]{AP3},
$\Omega^\flat_\varphi(\delta)\le2\,\Omega_\varphi(\delta)$ for every $\delta>0$.

Let $\varphi$ be a continuous function on $\R$, and suppose that the divided differences $D_{ik}$ of $\varphi$ at the
points $x_i$ and $x_k$, the quotients in \eqref{eq:comm}, satisfy \eqref{eq:signs}. By Lemma~\ref{lem:A}(b) the matrix
$\frac43(A-\gamma I)$ has zero diagonal and norm at most $1$. By Lemma~\ref{lem:test} the entrywise product of this
matrix with the numbers $D_{ik}$ has norm at least $\frac13\sum_rd_r$. So the two theorems of Aleksandrov and Peller give,
for $0<\delta\le\min_{i\ne k}\abs{x_i-x_k}$,
\begin{align*}
 \Omega_\varphi(\delta)&\ge\tfrac12\,\Omega^\flat_\varphi(\delta)&&\text{by \cite[Theorem~10.2]{AP2},}\\
 &\ge\tfrac12\cdot\tfrac\delta2\cdot\tfrac13\sum_{r=1}^md_r=\frac\delta{12}\sum_{r=1}^md_r&&\text{by \cite[Theorem~5.11]{AP3} for the set $\{x_i\}$.}
\end{align*}

For the function $f$ and the points of Section~\ref{sec:cantor}, where $d_r=\frac9{16}$ and the smallest distance is
at least $\frac67\cdot8^{-m}$, this gives $\Omega_f(\delta)\ge\frac3{64}\,m\,\delta$ for $0<\delta\le\frac67\cdot8^{-m}$.
For small $\delta$ the largest such $m$ is of the order $\log\frac1\delta$, and for the remaining $\delta\le1$ it is enough that $\Omega_f$ is nondecreasing. So we get
the lower estimate $\Omega_f(\delta)\ge\mathrm{const}\,\delta\,(1+\log\frac1\delta)$ for $0<\delta\le1$.

Proposition~\ref{prop:pairs} below proves a lower estimate of the same form directly, with
$t\le1/(2\kappa)$ in place of $\delta$. Its pairs of matrices are explicit and conjugate, and their eigenvalues are the
points $x_i$.

Lemma~\ref{lem:conj} below compares, for a matrix $T$, the difference $e^{tK}Te^{-tK}-T$ with the commutator $t[K,T]$ at a fixed $t$. Aleksandrov
and Peller use this comparison in the limit $t\to0$ in the proof of \cite[Theorem~10.1]{AP2}, where they pass from the
inequality $\norm{f(X)-f(Y)}\le\norm{X-Y}$ for unitarily equivalent self-adjoint operators to the inequality
$\norm{f(X)R-Rf(X)}\le\norm{XR-RX}$ for self-adjoint operators $X$ and $R$. Theorem~10.2 of \cite{AP2} is the
corresponding statement for the moduli of continuity.

\begin{lemma}\label{lem:conj}
Let $K$ be a real skew-symmetric $N\times N$ matrix, let $T$ be a complex $N\times N$ matrix, and let $W_t=\exp(tK)$ for
$t\ge0$. Then $W_t$ is orthogonal, and
\[
 \norm{W_tTW_t^*-T}\le t\,\norm{[K,T]},\qquad\norm{W_tTW_t^*-T-t[K,T]}\le t^2\,\norm K\,\norm{[K,T]}.
\]
\end{lemma}

\begin{proof}
Since $K$ commutes with $W_u$ and $W_u^*=\exp(-uK)$, the derivative of $u\mapsto W_uTW_u^*$ is $W_u[K,T]W_u^*$. Hence
\begin{equation}\label{eq:integral}
 W_tTW_t^*-T=\int_0^tW_u[K,T]W_u^*\,du ,
\end{equation}
which gives the first inequality.

We apply the first inequality to $[K,T]$ in place of $T$ and to $u$ in place of $t$,
and use $\norm{[K,[K,T]]}\le2\norm K\norm{[K,T]}$:
\[
 \norm{W_u[K,T]W_u^*-[K,T]}\le2u\,\norm K\,\norm{[K,T]} .
\]
Integration over $0\le u\le t$ in \eqref{eq:integral} gives the second inequality.
\end{proof}

Sections~\ref{sec:cantor}, \ref{sec:moduli} and~\ref{sec:unitary} apply Proposition~\ref{prop:pairs} below. In
Section~\ref{sec:rates} the commutator $[K,\varphi(X)]$ of \eqref{eq:comm} is estimated from below by Lemma~\ref{lem:levels} in place of
Lemma~\ref{lem:test}, and the proof of Proposition~\ref{prop:pairs} is used in place of its statement.

\begin{proposition}\label{prop:pairs}
Let $c_1,\dots,c_m>0$ and $d_1,\dots,d_m\ge0$, and let $\theta$ be a complex number of modulus $1$. Suppose that the
real numbers $x_i$, $i\in\{0,1\}^m$, and the complex function $\varphi$ on $\{x_i\}$ satisfy, for all strings $i\ne k$ of
level $r$,
\begin{equation}\label{eq:hyp}
 \abs{x_i-x_k}\ge c_r\qquad\text{and}\qquad
 (-1)^{r+1}\re\Bigl(\theta\,\frac{\varphi(x_i)-\varphi(x_k)}{x_i-x_k}\Bigr)\ge d_r .
\end{equation}
Let $X$ be the diagonal matrix with the entries $x_i$, let $K$ be the matrix \eqref{eq:K}, and put
$\kappa=\frac12\sum_{r=1}^m1/c_r$. Then $\norm K\le\kappa$. For $0<t\le1/(2\kappa)$ the real symmetric matrix
$Y=W_tXW_t^*$, $W_t=\exp(tK)$, is conjugate to $X$ and satisfies
\begin{equation}\label{eq:pairs}
 \frac t4\le\norm{X-Y}\le t\qquad\text{and}\qquad\norm{\varphi(X)-\varphi(Y)}\ge\frac t8\sum_{r=1}^md_r .
\end{equation}
\end{proposition}

\begin{proof}
For a fixed string $i$ there are $N/2^r$ strings $k$ of level $r$, and for each of them
$\abs{K_{ik}}\le2^r/(2Nc_r)$ by \eqref{eq:Aik} and \eqref{eq:hyp}. Hence
\[
 \sum_k\abs{K_{ik}}\le\sum_{r=1}^m\frac N{2^r}\cdot\frac{2^r}{2Nc_r}=\kappa .
\]
The absolute values of the entries of $K$ form a symmetric matrix, so $\norm K$ is at most the largest of these row sums.

Let $0<t\le1/(2\kappa)$, so that $t\norm K\le\frac12$. For every complex $N\times N$ matrix $T$, the second inequality
of Lemma~\ref{lem:conj} and the triangle inequality give
\begin{equation}\label{eq:lower}
 \norm{W_tTW_t^*-T}\ge t\,\norm{[K,T]}-t^2\,\norm K\,\norm{[K,T]}=t\,(1-t\norm K)\,\norm{[K,T]} .
\end{equation}

By the first inequality of Lemma~\ref{lem:conj} with $T=X$, by \eqref{eq:lower}, by \eqref{eq:commX} and by
Lemma~\ref{lem:A}(b),
\[
 \norm{X-Y}\le t\,\norm{A-\gamma I}\le t\qquad\text{and}\qquad
 \norm{X-Y}\ge t\,(1-t\norm K)\,\norm{A-\gamma I}\ge t\cdot\tfrac12\cdot\tfrac12 .
\]

By \eqref{eq:comm}, the commutator $[K,\varphi(X)]$ is the matrix $B$ of Lemma~\ref{lem:test} for the divided differences
$D_{ik}=(\varphi(x_i)-\varphi(x_k))/(x_i-x_k)$, and \eqref{eq:signs} holds by \eqref{eq:hyp}. So
$\norm{[K,\varphi(X)]}\ge\frac14\sum_rd_r$. Since $\varphi(Y)=W_t\varphi(X)W_t^*$, the inequality \eqref{eq:lower} with $T=\varphi(X)$ gives
\[
 \norm{\varphi(X)-\varphi(Y)}\ge t\,(1-t\norm K)\,\norm{[K,\varphi(X)]}\ge\frac t2\cdot\frac14\sum_{r=1}^md_r .\qedhere
\]
\end{proof}

\section{A function on a Cantor set}\label{sec:cantor}

Let $\cC$ be the set of the numbers $\sum_{j\ge1}8^{-j}\iota_j$ with digits $\iota_j\in\{0,1\}$. It is a compact subset of
$[0,\frac17]$. On $\cC$ we define
\begin{equation}\label{eq:f}
 f\Bigl(\sum_{j\ge1}8^{-j}\iota_j\Bigr)=\frac34\sum_{j\ge1}(-1)^{j+1}8^{-j}\iota_j .
\end{equation}

Lemma~\ref{lem:cantor} shows that the digits of a point of $\cC$ are unique, so that $f$ is well defined, and that the divided
differences of $f$ change their sign from each scale $8^{-r}$ to the next.

\begin{lemma}\label{lem:cantor}
Let $x$ and $x'$ be two points of $\cC$ given by two different digit sequences, and let $r$ be the first index at which
the sequences differ. Then, for the values $f(x)$ and $f(x')$ that \eqref{eq:f} assigns to these two sequences,
\begin{equation}\label{eq:cantor}
 \tfrac67\cdot8^{-r}\le\abs{x-x'}\le\tfrac87\cdot8^{-r}\qquad\text{and}\qquad
 \tfrac9{16}\le(-1)^{r+1}\,\frac{f(x)-f(x')}{x-x'}\le1 .
\end{equation}
\end{lemma}

\begin{proof}
We may assume that the $r$th digit is $1$ for $x$ and $0$ for $x'$. The digits after the $r$th one contribute to
$x-x'$, and to $\frac43(-1)^{r+1}(f(x)-f(x'))$, at most $\sum_{j>r}8^{-j}=\frac17\cdot8^{-r}$ in absolute value, and the
$r$th digits contribute $8^{-r}$ to both. Hence both numbers lie between $\frac67\cdot8^{-r}$ and $\frac87\cdot8^{-r}$. This
gives the bounds for $\abs{x-x'}$, and the quotient $(-1)^{r+1}(f(x)-f(x'))/(x-x')$ lies between
$\frac34\cdot\frac67\big/\frac87=\frac9{16}$ and $\frac34\cdot\frac87\big/\frac67=1$.
\end{proof}

By \eqref{eq:cantor}, $\abs{f(x)-f(x')}\le\abs{x-x'}$ on $\cC$. We extend $f$ to the real line: linearly on each
bounded interval of the complement of $\cC$, linearly on $[\frac17,1]$ from the value $f(\frac17)=\frac1{12}$ to the value
$0$ at $1$, and by $0$ outside $[0,1]$.

The complement of $\cC$ consists of bounded open intervals with end points in $\cC$ and of the half-lines
$(-\infty,0)$ and $(\frac17,\infty)$. On the closure of each of them the extension is continuous and piecewise linear
with slopes of modulus at most $1$: on a bounded interval the slope is a divided difference of $f$ at two points of
$\cC$, on $[\frac17,1]$ it is $-\frac7{72}$, and on $(-\infty,0]$ and $[1,\infty)$ it is $0$. So
$\abs{f(x)-f(y)}\le\abs{x-y}$ if $x$ and $y$ lie in one of these closures, or both in $\cC$.

For two other real numbers
$x<y$ there are points of $\cC$ in $[x,y]$, because otherwise $[x,y]$ would lie in one of the intervals or half-lines of the
complement, and $x$ and $y$ in its closure. Let $x'$ be the smallest and $y'$ the largest of them. No point of $\cC$ lies in
$[x,x')$ or in $(y',y]$, so $x$ and $x'$ are equal or lie in one of these closures, and so do $y'$ and $y$. Hence the
inequality holds for the pairs $x$, $x'$ and $x'$, $y'$ and $y'$, $y$, and $x\le x'\le y'\le y$.

Each value of $f$ outside $\cC$ lies between two values of $f$ on $\cC$, because $f$ is linear on each bounded interval
of the complement and on $[\frac17,1]$, and its value $0$ at the point $1$ and outside $[0,1]$ is $f(0)$.
On $\cC$ the largest value of $f$ is $\frac34\sum_{j\text{ odd}}8^{-j}$, which is $\frac2{21}$, and the smallest
value is $-\frac34\sum_{j\text{ even}}8^{-j}$, which is $-\frac1{84}$.

So the extended function, again called $f$, is
real and continuous, it vanishes outside $[0,1]$, and
\begin{equation}\label{eq:fnorms}
 \norm f_{L^\infty}=\tfrac2{21},\qquad\abs{f(x)-f(y)}\le\abs{x-y}\quad\text{for all real }x,y .
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $f$ be the function defined above.

\emph{Step~1: the pairs for $\delta\le\frac1{16}$.} Let $0<\delta\le\frac1{16}$, and let $m\ge1$ be the integer with
\begin{equation}\label{eq:m}
 8^m\le\frac1{2\delta}<8^{m+1}.
\end{equation}

We take the $N=2^m$ points $x_i=\sum_{j=1}^m8^{-j}i_j$ of $\cC$, $i\in\{0,1\}^m$. Two different strings $i$ and $k$ of
level $r$ give two points of $\cC$ whose digits first differ at the index $r$. By Lemma~\ref{lem:cantor} the hypotheses
\eqref{eq:hyp} of Proposition~\ref{prop:pairs} hold with
\[
 \varphi=f,\qquad\theta=1,\qquad c_r=\tfrac67\cdot8^{-r},\qquad d_r=\tfrac9{16}.
\]

Then $\kappa=\frac7{12}\sum_{r=1}^m8^r\le\frac23\cdot8^m$, so that $2\kappa\delta\le\frac43\cdot8^m\delta\le\frac23$ by
\eqref{eq:m}, and Proposition~\ref{prop:pairs} applies with $t=\delta$. It gives a real symmetric matrix $Y$ that is
conjugate to the diagonal matrix $X$ of the points $x_i$, so that all eigenvalues of $X$ and $Y$ lie in
$[0,\frac17]$, such that
\begin{equation}\label{eq:mainpair}
 \frac\delta4\le\norm{X-Y}\le\delta\qquad\text{and}\qquad\norm{f(X)-f(Y)}\ge\frac\delta8\cdot\frac{9m}{16}=\frac{9}{128}\,m\,\delta .
\end{equation}

\emph{Step~2: comparison of $m$ with $1+\log\frac1\delta$.} If $\log\frac1\delta\le5$, then $\frac16(1+\log\frac1\delta)\le1\le m$.
If $\log\frac1\delta>5$, then \eqref{eq:m} gives $m>(\log\frac1\delta-\log16)/\log8$, and this is larger than
$\frac16(1+\log\frac1\delta)$: this inequality is equivalent to $(6-\log8)\log\frac1\delta>6\log16+\log8$, and it
holds because $(6-\log8)\log\frac1\delta>5\,(6-\log 8)>6\log16+\log8$; the last inequality is $30>42\log2$, and
$\log2<\frac57$. In both cases
\[
 \norm{f(X)-f(Y)}\ge\frac{9}{128}\cdot\frac16\,\delta\Bigl(1+\log\frac1\delta\Bigr)=\frac3{256}\,\delta\Bigl(1+\log\frac1\delta\Bigr).
\]

\emph{Step~3: the range $\frac1{16}<\delta\le1$.} The pair $X$, $Y$ constructed for $\frac1{16}$ has $\norm{X-Y}\le\frac1{16}<\delta$ and
$\norm{f(X)-f(Y)}\ge\frac9{128}\cdot\frac1{16}=\frac9{2048}$. Since $\delta(1+\log\frac1\delta)\le1$ on $(0,1]$, 
Theorem~\ref{thm:main} holds with $c=\frac9{2048}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:smooth}]
For $m\ge1$ let $\chi_m$ be a nonnegative function of class $C^\infty$ with integral $1$ that vanishes outside the
interval $[-10^{-5}8^{-m},10^{-5}8^{-m}]$, and let $f_m=f*\chi_m$ be the convolution. By \eqref{eq:fnorms},
\[
 \norm{f_m}_{L^\infty}\le1,\qquad\norm{f_m'}_{L^\infty}\le1,\qquad\norm{f_m-f}_{L^\infty}\le10^{-5}8^{-m},
\]
and $f_m$ vanishes outside $[-\frac12,\frac32]$.

The functions $x\mapsto f_m(x-3m)$, $m\ge1$, vanish outside the pairwise
disjoint intervals $[3m-\frac12,3m+\frac32]$. Their sum
\[
 F(x)=\sum_{m\ge1}f_m(x-3m)
\]
is therefore a real function of class $C^\infty$ with $\norm F_{L^\infty}\le1$ and $\norm{F'}_{L^\infty}\le1$. Aleksandrov
and Peller glue translated functions in a similar way in the proof of \cite[Theorem~9.9]{AP3}.

Let $0<\delta\le\frac1{16}$, and let $m$, $X$ and $Y$ be as in the proof of Theorem~\ref{thm:main}. The matrices $X+3mI$
and $Y+3mI$ are conjugate, and their eigenvalues lie in $[3m,3m+\frac17]$, where $F(x)=f_m(x-3m)$. Hence, by
\eqref{eq:mainpair},
\begin{align*}
 \norm{F(X+3mI)-F(Y+3mI)}&=\norm{f_m(X)-f_m(Y)}\\
 &\ge\norm{f(X)-f(Y)}-2\cdot10^{-5}8^{-m}\ge\frac9{128}\,m\,\delta-\frac{32}{10^5}\,\delta ,
\end{align*}
because $8^{-m}<16\delta$ by \eqref{eq:m}.

The right side is at least $\frac1{15}\,m\,\delta$, because $m\ge1$ and $\frac9{128}-\frac{32}{10^5}>\frac1{15}$. The comparison of $m$
with $1+\log\frac1\delta$ in the proof of Theorem~\ref{thm:main} gives the lower estimate
$\frac1{90}\,\delta\,(1+\log\frac1\delta)$ for $\delta\le\frac1{16}$.

For $\frac1{16}<\delta\le1$ the pair constructed
for $\frac1{16}$ gives the lower estimate $\frac1{15}\cdot\frac1{16}$. So Theorem~\ref{thm:smooth} holds with $c=\frac1{240}$.
\end{proof}

\section{Arbitrary moduli of continuity and ordered pairs}\label{sec:moduli}

Let $\omega$ be a modulus of continuity as in \eqref{eq:modulus}, and let $\omega_*$ be defined by \eqref{eq:omegastar}.
Two consequences of the subadditivity and of the monotonicity of $\omega$ are used several times: $\omega(nt)\le n\,\omega(t)$ for every integer
$n\ge1$, and $\omega(t)\le2\,\omega(t')$ whenever $t\le2t'$.

We say that a function $f$ on a set of real numbers has
the modulus of continuity $\omega$ if $\abs{f(x)-f(y)}\le\omega(\abs{x-y})$ for all $x$, $y$ of the set.

\begin{proof}[Proof of Theorem~\ref{thm:modulus}]
We may assume that $\omega$ is not identically zero. Then $\omega(t)>0$ for all $t>0$: if $\omega(t)=0$ for some
$t>0$, then $\omega(t_0)\le n\,\omega(t_0/n)\le n\,\omega(t)=0$ for every $t_0>0$ and every integer $n\ge t_0/t$.

\emph{Step~1: the scales.} Put $a_j=\omega(8^{-j})$ for $j\ge0$. The sequence $(a_j)$ is nonincreasing and positive, it
tends to $0$, and $a_{j-1}\le8a_j$. We choose indices $1=j_1<j_2<\cdots$ by
\begin{equation}\label{eq:jl}
 j_{l+1}=\min\{j>j_l:\ a_j\le\tfrac14a_{j_l}\}.
\end{equation}

\emph{Step~2: the function on a Cantor set.} Let $\cC_\omega$ be the set of the numbers $\sum_{l\ge1}8^{-j_l}\iota_l$
with $\iota_l\in\{0,1\}$, a compact subset of $[0,\frac17]$, and put
\begin{equation}\label{eq:fomega}
 f\Bigl(\sum_{l\ge1}8^{-j_l}\iota_l\Bigr)=\frac14\sum_{l\ge1}(-1)^{l+1}a_{j_l}\iota_l .
\end{equation}

Let $x$ and $x'$ be two points of $\cC_\omega$ whose digit sequences first differ at the index $l$. As in the proof of
Lemma~\ref{lem:cantor}, the later digits contribute to $x-x'$ at most $\frac17\cdot8^{-j_l}$ in absolute value. They
contribute to $4(f(x)-f(x'))$ at most $\sum_{l'>l}a_{j_{l'}}\le a_{j_l}(\frac14+\frac1{16}+\cdots)=\frac13a_{j_l}$, by
\eqref{eq:jl}. Hence
\begin{equation}\label{eq:level}
 \tfrac67\cdot8^{-j_l}\le\abs{x-x'}\le\tfrac87\cdot8^{-j_l},\qquad\tfrac16a_{j_l}\le\abs{f(x)-f(x')}\le\tfrac13a_{j_l},
\end{equation}
and the quotient $(f(x)-f(x'))/(x-x')$ has the sign $(-1)^{l+1}$. In particular the digits of a point of $\cC_\omega$
are unique, and $f$ is well defined.

Since $8^{-j_l}\le2\cdot\frac67\cdot8^{-j_l}\le2\abs{x-x'}$,
we get $\abs{f(x)-f(x')}\le\frac13a_{j_l}\le\frac23\,\omega(\abs{x-x'})$. So $f$ has the modulus of continuity $\omega$ on
$\cC_\omega$. Its values there lie between $-\frac14(\frac14+\frac1{64}+\cdots)a_1=-\frac1{15}a_1$ and
$\frac14(1+\frac1{16}+\cdots)a_1=\frac4{15}a_1$.

\emph{Step~3: the extension.} For use in Step~4 we prescribe in addition
\[
 f(2+t)=\tfrac12\,\omega(t)\quad(0\le t\le1),\qquad f(x)=0\quad(x\le-1\text{ or }x\ge4).
\]
On $[2,3]$ the prescribed values have the modulus of continuity $\frac12\omega$, because subadditivity gives
$\omega(t)-\omega(t')\le\omega(t-t')$ for $t'\le t$.

The three sets $\cC_\omega$, $[2,3]$ and $\R\setminus(-1,4)$ have distances at least $1$ from each other.
All prescribed values lie in $[-\frac1{15}\omega(1),\frac12\omega(1)]$, so two of them differ by at most $\omega(1)$,
which equals $\omega(\abs{x-y})$ when $\abs{x-y}\ge1$.

Let $\mathcal E$ be the closed set
$\cC_\omega\cup[2,3]\cup(\R\setminus(-1,4))$. We have shown that the prescribed values satisfy
$\abs{f(x)-f(y)}\le\omega(\abs{x-y})$ for all $x$, $y$ in $\mathcal E$.

Since $\omega$ is nondecreasing and subadditive, $(x,y)\mapsto\omega(\abs{x-y})$ satisfies the triangle inequality.
Therefore the function
\[
 x\longmapsto\inf_{u\in\mathcal E}\bigl(f(u)+\omega(\abs{x-u})\bigr)
\]
agrees with $f$ on $\mathcal E$ and has the modulus of continuity $\omega$ on $\R$. Replacing its values above
$\frac12\omega(1)$ by $\frac12\omega(1)$ and its values below $-\frac12\omega(1)$ by $-\frac12\omega(1)$ changes neither of
these two properties.

The result is a real continuous function on $\R$, again called $f$, which vanishes outside
$(-1,4)$ and satisfies
\begin{equation}\label{eq:fomeganorms}
 \abs{f(x)-f(y)}\le\omega(\abs{x-y}),\qquad\norm f_{L^\infty}\le\tfrac12\,\omega(1).
\end{equation}

\emph{Step~4: the pair with the eigenvalues $2$ and $2+\delta$.} For $0<\delta\le1$ the diagonal matrices with the entries $(2,2+\delta)$ and
$(2+\delta,2)$ are conjugate by a permutation matrix, their difference has norm $\delta$, and their images under $f$
differ by $f(2+\delta)-f(2)=\frac12\omega(\delta)$ in norm.

If $\frac1{16}<\delta\le1$ this pair proves the theorem
with any $c\le\frac1{32}$, because
\begin{equation}\label{eq:large}
 \omega_*(\delta)=\delta\int_\delta^\infty\frac{\omega(t)}{t^2}\,dt\le\omega(1)\le16\,\omega(\tfrac1{16})\le16\,\omega(\delta).
\end{equation}
The first inequality holds because $\omega\le\omega(1)$ and $\delta\int_\delta^\infty t^{-2}\,dt=1$, the second because
$\omega(16\,t)\le16\,\omega(t)$, and the third because $\omega$ is nondecreasing. So
$\frac12\omega(\delta)\ge\frac1{32}\,\omega_*(\delta)$.

\emph{Step~5: the pairs for $\delta\le\frac1{16}$.} Let $0<\delta\le\frac1{16}$, let $m\ge1$ be the integer of \eqref{eq:m}, and
let $m'\ge1$ be the number of indices $j_l$ that are at most $m$.

We take the $2^{m'}$ points
$x_i=\sum_{l=1}^{m'}8^{-j_l}i_l$ of $\cC_\omega$, $i\in\{0,1\}^{m'}$. By \eqref{eq:level} the hypotheses \eqref{eq:hyp}
hold, with $m'$ in place of $m$, the index $l$ in place of $r$, and
\[
 \varphi=f,\qquad\theta=1,\qquad c_l=\tfrac67\cdot8^{-j_l},\qquad d_l=\frac{\frac16a_{j_l}}{\frac87\cdot8^{-j_l}}=\tfrac7{48}\cdot8^{j_l}a_{j_l}.
\]

Here $\kappa=\frac7{12}\sum_{l\le m'}8^{j_l}\le\frac7{12}\sum_{j\le m}8^j\le\frac23\cdot8^m$, so $2\kappa\delta\le\frac23$ as in
Section~\ref{sec:cantor}. Proposition~\ref{prop:pairs} with $t=\delta$ gives conjugate real symmetric matrices $X$ and $Y$
with eigenvalues in $[0,\frac17]$ such that
\begin{equation}\label{eq:sel}
 \norm{X-Y}\le\delta\qquad\text{and}\qquad\norm{f(X)-f(Y)}\ge\frac7{384}\,\delta\sum_{l=1}^{m'}8^{j_l}a_{j_l}.
\end{equation}

\emph{Step~6: comparison with $\omega_*$.} We split the integral in \eqref{eq:omegastar} at the points
$8^{-m},8^{1-m},\dots,1$. By \eqref{eq:m}, $2\delta\le8^{-m}<16\delta$. On $[\delta,8^{-m}]$ we have $\omega\le a_m$, on
$[8^{-j},8^{1-j}]$ we have $\omega\le a_{j-1}\le8a_j$, and $\omega=a_0\le8a_1$ on $[1,\infty)$. Hence
\begin{equation}\label{eq:split}
 \omega_*(\delta)\le a_m+\delta\sum_{j=1}^m8a_j\,(8^j-8^{j-1})+8\,\delta\,a_1\le a_m+8\,\delta\sum_{j=1}^m8^ja_j .
\end{equation}
In the second inequality, $8a_j\,(8^j-8^{j-1})=7\cdot8^ja_j$, and $8a_1$ is the term with $j=1$ of the sum on the right.

The indices $j\le m$ that are not among $j_1,\dots,j_{m'}$ are of two kinds. If $j_{l-1}<j<j_l$ with $2\le l\le m'$,
then the index $j'=j_l-1$ also lies strictly between $j_{l-1}$ and $j_l$, so that
$a_j\le a_{j_{l-1}}<4a_{j'}\le32a_{j_l}$, the second relation by the minimality in \eqref{eq:jl} and the third by
$a_{j_l-1}\le8a_{j_l}$, and the sum of $8^ja_j$ over these $j$ is
at most $32a_{j_l}\sum_{j<j_l}8^j\le\frac{32}7\cdot8^{j_l}a_{j_l}$.

If $j_{m'}<j\le m$, then $j_{m'}<m<j_{m'+1}$ and $a_j\le a_{j_{m'}}<4a_m$, again by
\eqref{eq:jl}, and the sum of $8^ja_j$ over these $j$ is at most $4a_m\cdot\frac87\cdot8^m\le\frac{16}{7\delta}\,a_m$.
Hence
\[
 \sum_{j=1}^m8^ja_j\le\Bigl(1+\frac{32}7\Bigr)\sum_{l=1}^{m'}8^{j_l}a_{j_l}+\frac{16}{7\delta}\,a_m .
\]
Together with \eqref{eq:split} and $a_m=\omega(8^{-m})\le\omega(16\delta)\le16\,\omega(\delta)$,
\[
 \omega_*(\delta)\le\Bigl(1+\frac{128}7\Bigr)a_m+8\Bigl(1+\frac{32}7\Bigr)\delta\sum_{l=1}^{m'}8^{j_l}a_{j_l}
 \le309\,\omega(\delta)+45\,\delta\sum_{l=1}^{m'}8^{j_l}a_{j_l} .
\]

The first term on the right is $618$ times the number $\frac12\omega(\delta)$ of Step~4, and by \eqref{eq:sel} the
second term is at most $45\cdot\frac{384}7\le2469$ times $\norm{f(X)-f(Y)}$ for the pair of Step~5. The pairs of Steps~4 and~5 are
conjugate, have their eigenvalues in $[0,3]$ and satisfy $\norm{X-Y}\le\delta$. So $\omega_*(\delta)$ is at most
$618+2469\le3100$ times the larger of the two numbers $\norm{f(X)-f(Y)}$, one for each pair, and one of the two
pairs satisfies
$\norm{f(X)-f(Y)}\ge c\,\omega_*(\delta)$ with $c=\frac1{3100}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:smoothmod}]
Let $c$ be the number of Theorem~\ref{thm:modulus}. We may assume that $\omega$ is not identically zero.

\emph{Step~1: rescaling.} Let $R=8^l$ with an integer $l\ge1$. The function $\omega_R(u)=\omega(R\min(u,1))$ is a modulus
of continuity, and it is constant on $[1,\infty)$. Let $f^{(R)}$ be the function constructed in the proof of Theorem~\ref{thm:modulus}
for $\omega_R$, and put $f_R(x)=f^{(R)}(x/R)$.

Then $f_R$ vanishes outside $(-R,4R)$, and
\[
 \abs{f_R(x)-f_R(y)}\le\omega\bigl(\min(\abs{x-y},R)\bigr)\le\omega(\abs{x-y}),\qquad\norm{f_R}_{L^\infty}\le\tfrac12\,\omega(R).
\]

Let $0<\delta\le R$. Theorem~\ref{thm:modulus} for $\omega_R$ and $\delta/R$ gives conjugate real symmetric matrices
$X_0$, $Y_0$ with eigenvalues in $[0,3]$ and $\norm{X_0-Y_0}\le\delta/R$. The matrices $X=RX_0$ and $Y=RY_0$ are
conjugate, they have their eigenvalues in $[0,3R]$, they satisfy $\norm{X-Y}\le\delta$, and $f_R(X)=f^{(R)}(X_0)$,
$f_R(Y)=f^{(R)}(Y_0)$.

The lower estimate of Theorem~\ref{thm:modulus} for the pair $X_0$, $Y_0$ and the substitution
$t=Ru$ in \eqref{eq:omegastar} for $\omega_R$ give
\begin{equation}\label{eq:fR}
 \norm{f_R(X)-f_R(Y)}\ge c\,\frac\delta R\int_{\delta/R}^\infty\frac{\omega(R\min(u,1))}{u^2}\,du
 =c\,\delta\int_\delta^\infty\frac{\omega(\min(t,R))}{t^2}\,dt .
\end{equation}

\emph{Step~2: smoothing and gluing.} Choose $\varepsilon_R\in(0,1]$ with $\omega(\varepsilon_R)\le1/R$, and a nonnegative
function $\chi_R$ of class $C^\infty$ with integral $1$ that vanishes outside $[-\varepsilon_R,\varepsilon_R]$. The
convolution $F_R=f_R*\chi_R$ is of class $C^\infty$, it vanishes outside $(-R-1,4R+1)$, and
\[
 \abs{F_R(x)-F_R(y)}\le\omega(\abs{x-y}),\qquad\norm{F_R}_{L^\infty}\le\tfrac12\,\omega(R),\qquad
 \norm{F_R-f_R}_{L^\infty}\le\omega(\varepsilon_R)\le\frac1R .
\]

The function $x\mapsto F_R(x-10R)$ vanishes outside the interval $\Delta_R=[9R-1,14R+1]$. For two powers $R<R'$ of $8$
the distance between $\Delta_R$ and $\Delta_{R'}$ is at least $9R'-14R-2\ge\frac{29}4R'-2\ge R'$. In particular the
intervals $\Delta_{8^l}$, $l\ge1$, are pairwise disjoint, and
\[
 F(x)=\sum_{l\ge1}F_{8^l}(x-10\cdot8^l)
\]
is a real function of class $C^\infty$ on $\R$.

We check that $\abs{F(x)-F(y)}\le\omega(\abs{x-y})$ for real $x$, $y$. If neither point lies in one of the intervals,
then $F(x)=F(y)=0$. If both points lie in one interval $\Delta_R$, or if one of them lies in $\Delta_R$ and the other
one in none of the intervals, then $F(x)-F(y)=F_R(x-10R)-F_R(y-10R)$.

If $x\in\Delta_R$ and $y\in\Delta_{R'}$ with $R<R'$, then $\abs{x-y}\ge R'$ and
\[
 \abs{F(x)-F(y)}\le\tfrac12\omega(R)+\tfrac12\omega(R')\le\omega(R')\le\omega(\abs{x-y}).
\]
So $\omega_F\le\omega$. If
$\omega$ is bounded, then $\norm F_{L^\infty}\le\frac12\sup\omega$.

\emph{Step~3: the lower estimate.} Fix $\delta>0$ and let $R=8^l\ge\delta$. The matrices $X+10R\,I$ and $Y+10R\,I$, with
$X$ and $Y$ from Step~1, are conjugate, and their eigenvalues lie in $[10R,13R]\subset\Delta_R$, where
$F(x)=F_R(x-10R)$. Hence, by \eqref{eq:fR} and by $\norm{F_R-f_R}_{L^\infty}\le\frac1R$,
\[
 \norm{F(X+10R\,I)-F(Y+10R\,I)}=\norm{F_R(X)-F_R(Y)}\ge c\,\delta\int_\delta^\infty\frac{\omega(\min(t,R))}{t^2}\,dt-\frac2R .
\]
As $l\to\infty$ the right side tends to $c\,\omega_*(\delta)$ by monotone convergence, also when $\omega_*(\delta)=\infty$.
This proves \eqref{eq:smoothmod}.

\emph{Step~4: the modulus of continuity of $F$.} By Step~3 of the proof of Theorem~\ref{thm:modulus}, for $0\le t\le R$
we have $f_R(2R+t)-f_R(2R)=\frac12\omega_R(t/R)=\frac12\omega(t)$. The points $12R$ and $12R+t$ lie in $\Delta_R$,
where $F(x)=F_R(x-10R)$, and $\norm{F_R-f_R}_{L^\infty}\le\frac1R$. Hence
$F(12R+t)-F(12R)\ge\frac12\omega(t)-\frac2R$, and $l\to\infty$ gives $\omega_F(t)\ge\frac12\omega(t)$ for every $t>0$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:holder}]
Let $f$ and $c$ be as in Theorem~\ref{thm:main}, and let $0<\alpha<1$. Aleksandrov and Peller use the following argument in the proof of \cite[Theorem~7.1]{AP4}. By \eqref{eq:fnorms}, for $x\ne y$,
\[
 \frac{\abs{f(x)-f(y)}}{\abs{x-y}^\alpha}=\Bigl(\frac{\abs{f(x)-f(y)}}{\abs{x-y}}\Bigr)^{\alpha}\abs{f(x)-f(y)}^{1-\alpha}
 \le\bigl(\tfrac4{21}\bigr)^{1-\alpha}\le1 .
\]

Put $\delta=\exp(-\frac1{1-\alpha})$, so that $\delta^{1-\alpha}=e^{-1}$ and $1+\log\frac1\delta\ge\frac1{1-\alpha}$.
Theorem~\ref{thm:main} gives conjugate real symmetric matrices $X$ and $Y$ with $\norm{X-Y}\le\delta$ and
\[
 \norm{f(X)-f(Y)}\ge c\,\delta\Bigl(1+\log\frac1\delta\Bigr)\ge\frac{c\,\delta^{1-\alpha}}{1-\alpha}\,\delta^\alpha
 \ge\frac{c\,e^{-1}}{1-\alpha}\,\norm{X-Y}^\alpha .
\]
This is \eqref{eq:holder} with the constant $c\,e^{-1}$; in particular $X\ne Y$. This proves part~(a).

For part~(b), the function $\omega(t)=t^\alpha$ is a modulus of continuity with
$\omega_*(\delta)=\delta^\alpha/(1-\alpha)$ for every $\delta>0$. Theorem~\ref{thm:smoothmod} gives a real function
$F_\alpha$ of class $C^\infty$ with $\omega_{F_\alpha}(t)\le t^\alpha$, that is, $\norm{F_\alpha}_{\Lambda_\alpha}\le1$, and with
$\Omega_{F_\alpha}(\delta)\ge\frac1{3100}\,\delta^\alpha/(1-\alpha)$. So both parts hold with $c'=\frac1{3100}$,
which is smaller than $c\,e^{-1}$ for $c=\frac9{2048}$.
\end{proof}

\begin{proposition}\label{prop:ordered}
Let $f$ be a continuous function on $\R$, let $\delta>0$, and let $X$, $Y$ be self-adjoint matrices of the same size with
$\norm{X-Y}\le\delta$. Then there is a self-adjoint matrix $Z$ such that
\begin{gather*}
 X\le Z\le X+\delta I,\qquad Y\le Z\le Y+\delta I,\\
 \max\bigl(\norm{f(Z)-f(X)},\norm{f(Z)-f(Y)}\bigr)\ge\tfrac12\,\norm{f(X)-f(Y)} .
\end{gather*}
\end{proposition}

\begin{proof}
Let $(Y-X)_+$ and $(Y-X)_-$ be the positive and the negative part of the self-adjoint matrix $Y-X$. They are positive
semidefinite matrices of norm at most $\delta$, and their difference is $Y-X$.

Put $Z=X+(Y-X)_+$. Then
$Z-X=(Y-X)_+$ and $Z-Y=(Y-X)_-$, which gives the four order relations. The last inequality holds because
\[
 f(X)-f(Y)=\bigl(f(X)-f(Z)\bigr)+\bigl(f(Z)-f(Y)\bigr).\qedhere
\]
\end{proof}

By Proposition~\ref{prop:ordered}, the lower estimates of Theorems~\ref{thm:main}, \ref{thm:smooth}, \ref{thm:modulus} and
\ref{thm:smoothmod} hold, with the constants halved, for the pair $X$, $Z$ or the pair $Y$, $Z$.

If $X$ and $Y$ are
real symmetric, then so is $Z$. By the order relations of Proposition~\ref{prop:ordered}, the eigenvalues of $Z$ lie
within $\delta$ of the interval that contains the eigenvalues of $X$ and $Y$. Two matrices $X\le Z$ with $X\ne Z$ are
not conjugate, because their traces differ.

\section{A bounded analytic function with alternating values}\label{sec:interp}

The function $g$ of Theorem~\ref{thm:unitary} is a primitive of a bounded analytic function $H$ whose values at certain
points of $\D$ alternate in sign. This makes the divided differences of $g$ on a Cantor set of the circle alternate as in
Section~\ref{sec:cantor} (Lemma~\ref{lem:dd}). From here on,
\[
 M=10^{24}\qquad\text{and}\qquad\lambda=1-10^{-6}.
\]

The number $1/M$ is the ratio of this Cantor set, and $\lambda$ is the modulus of the prescribed values of $H$. The proofs
use that $14M^{-1/2}\le1-\lambda^2\le2\cdot10^{-6}$: the first inequality in Lemma~\ref{lem:H}, the second in
Lemma~\ref{lem:dd}.

A \emph{word} is a finite sequence $v=(v_1,\dots,v_{r-1})$ of digits $0$ and $1$, where $r\ge1$; for $r=1$ it is the
empty word. We write $\abs v=r-1$ for the length of $v$. The words of length $r-1$ are the common initial parts of two
strings of level $r$ in the sense of Section~\ref{sec:scheme}.

To a word $v$ of length $r-1$ we attach
\begin{equation}\label{eq:zv}
 s_v=M^{-r},\qquad x_v=\sum_{j=1}^{r-1}M^{-j}v_j,\qquad z_v=(1-s_v)\,e^{\ii(x_v+s_v/2)} .
\end{equation}
The point $z_v$ lies in $\D$ at the distance $s_v$ from $\T$, and its argument $x_v+s_v/2$ lies midway between the
numbers $x_v$ and $x_v+s_v$.

In Lemma~\ref{lem:dd} two strings of level $r$ with the common initial part $v$ give two points of the circle, $e^{\ii x}$ with a number $x$ near $x_v$ for the string whose $r$th digit is $0$, and
$e^{\ii x}$ with a number $x$ near $x_v+s_v$ for the string whose $r$th digit is $1$. The function
$H$ takes the value $\lambda\,(-1)^{\abs v}$ at $z_v$.

\begin{lemma}\label{lem:G}
The points $z_v$ are pairwise different. For every finite set $\mathcal V$ of words, the matrix $G$ with the entries
\[
 G_{vv'}=\frac{\sqrt{(1-\abs{z_v}^2)(1-\abs{z_{v'}}^2)}}{1-z_v\overline{z_{v'}}}\qquad(v,v'\in\mathcal V)
\]
satisfies $\norm{G-I}\le7M^{-1/2}$.
\end{lemma}

\begin{proof}
The matrix $G$ is Hermitian and its diagonal entries are $1$, so $\norm{G-I}$ is at most the largest of the sums
$\sum_{v'\ne v}\abs{G_{vv'}}$. Fix a word $v$ of length $r-1$. We use $1-\abs{z_{v'}}^2\le2s_{v'}$ and
$\abs{1-z_v\overline{z_{v'}}}\ge1-\abs{z_v}\abs{z_{v'}}\ge\max(s_v,s_{v'})$.

\emph{First case: one word is an initial segment of the other.} Let $v'\ne v$ be a word such that one of $v$, $v'$ is an initial segment of the other, and let $a\ge1$ be the difference
of their lengths. Then $\abs{z_v}\ne\abs{z_{v'}}$, so that $z_v\ne z_{v'}$, and
\[
 \abs{G_{vv'}}\le\frac{2\sqrt{s_vs_{v'}}}{\max(s_v,s_{v'})}=2M^{-a/2}.
\]
For each $a$ there are at most $2^a+1$ such words $v'$.

\emph{Second case: the two words have different digits at some index.} Let $v'$ be a word of length $l-1$ that is not of this kind, and let $j$ be the first index with $v'_j\ne v_j$; then
$j<r$ and $j<l$. The arguments $x_v+s_v/2$ and $x_{v'}+s_{v'}/2$ of $z_v$ and $z_{v'}$ differ by a number $\vartheta$
with
\[
 \abs\vartheta\ge M^{-j}-\sum_{j'>j}M^{-j'}-\tfrac12M^{-j-1}\ge\tfrac12M^{-j}\qquad\text{and}\qquad\abs\vartheta\le1 .
\]
Here $M^{-j}$ comes from the digits with the index $j$, the sum bounds the contribution of the later digits to
$x_v-x_{v'}$, and $\frac12M^{-j-1}$ bounds $\frac12\abs{s_v-s_{v'}}$, because $r>j$ and $l>j$. The bound
$\abs\vartheta\le1$ holds because both arguments lie in $[0,\frac2M]$.
So $z_v\ne z_{v'}$.

The number $z_v\overline{z_{v'}}$ has the modulus $\abs{z_v}\abs{z_{v'}}$ and the argument $\vartheta$ or
$-\vartheta$, so
\begin{align*}
 \abs{1-z_v\overline{z_{v'}}}&\ge\bigl|\im\bigl(z_v\overline{z_{v'}}\bigr)\bigr|=\abs{z_v}\abs{z_{v'}}\abs{\sin\vartheta}\\
 &\ge(1-M^{-1})^2\,\tfrac2\pi\abs\vartheta&&\text{because $\abs{\sin\vartheta}\ge\tfrac2\pi\abs\vartheta$ for $\abs\vartheta\le1$,}\\
 &\ge\tfrac18M^{-j}&&\text{because $\abs\vartheta\ge\tfrac12M^{-j}$,}
\end{align*}
and
\[
 \abs{G_{vv'}}\le16\,M^{j}\sqrt{s_vs_{v'}}=16\,M^{-(r-j)/2}M^{-(l-j)/2}.
\]
For given $j$ and $l$ there are $2^{l-j-1}$ such words $v'$.

With $q=M^{-1/2}=10^{-12}$, and with $a=r-j$ and $a'=l-j$ in the second case, the two cases together give
\[
 \sum_{v'\ne v}\abs{G_{vv'}}\le\sum_{a\ge1}2\,(2^a+1)\,q^a+16\sum_{a\ge1}q^a\sum_{a'\ge1}2^{a'-1}q^{a'}
 =\frac{4q}{1-2q}+\frac{2q}{1-q}+\frac{16\,q^2}{(1-q)(1-2q)}\le7q .\qedhere
\]
\end{proof}

\begin{lemma}\label{lem:H}
There is an analytic function $H$ on $\D$ such that $\abs{H(z)}\le1$ for all $z\in\D$ and
\begin{equation}\label{eq:Hvalues}
 H(z_v)=\lambda\,(-1)^{\abs v}\qquad\text{for every word }v .
\end{equation}
\end{lemma}

\begin{proof}
Let $\mathcal V$ be a finite set of words, and let $J$ be the diagonal matrix with the entries $(-1)^{\abs v}$,
$v\in\mathcal V$. By Lemma~\ref{lem:G},
\[
 G-\lambda^2JGJ=(1-\lambda^2)I+(G-I)-\lambda^2J(G-I)J\ge\bigl(1-\lambda^2-2\cdot7M^{-1/2}\bigr)I\ge0 ,
\]
because $1-\lambda^2\ge10^{-6}$. The entries of $G-\lambda^2JGJ$ are
\[
 \sqrt{1-\abs{z_v}^2}\;\frac{1-\lambda(-1)^{\abs v}\cdot\lambda(-1)^{\abs{v'}}}{1-z_v\overline{z_{v'}}}\;\sqrt{1-\abs{z_{v'}}^2},
\]
so the matrix with the entries $\bigl(1-\lambda(-1)^{\abs v}\,\lambda(-1)^{\abs{v'}}\bigr)/(1-z_v\overline{z_{v'}})$ is positive
semidefinite.

Pick's theorem \cite{Pick}, \cite[Chapter~I, Section~2]{Garnett}, in its form for functions bounded by $1$, says that for pairwise different points
$z_1,\dots,z_n$ of $\D$ and complex numbers $w_1,\dots,w_n$ there is an analytic function on $\D$ with modulus at most
$1$ and the values $w_j$ at the points $z_j$ if and only if the matrix with the entries
$(1-w_j\overline{w_k})/(1-z_j\overline{z_k})$ is positive semidefinite. So there is an analytic function
$H_{\mathcal V}$ on $\D$ with $\abs{H_{\mathcal V}}\le1$ and $H_{\mathcal V}(z_v)=\lambda\,(-1)^{\abs v}$ for all
$v\in\mathcal V$.

Let $\mathcal V_l$ be the set of all words of length less than $l$. By Montel's theorem a subsequence of
$(H_{\mathcal V_l})_{l\ge1}$ converges uniformly on compact subsets of $\D$, and its limit $H$ has the two properties.
\end{proof}

We fix a function $H$ as in Lemma~\ref{lem:H} and put
\begin{equation}\label{eq:g}
 g(z)=z\int_0^1H(uz)\,du\qquad(z\in\D).
\end{equation}
Then $g$ is analytic in $\D$, $g(0)=0$ and $g'=H$, so that $\abs{g(z)-g(z')}\le\abs{z-z'}$ for $z,z'\in\D$. Hence $g$
extends to a continuous function on the closed disc, again called $g$, with
\begin{equation}\label{eq:gnorms}
 \abs{g(z)}\le\abs z\le1\qquad\text{and}\qquad\abs{g(z)-g(z')}\le\abs{z-z'}\qquad\text{for }\abs z\le1,\ \abs{z'}\le1 .
\end{equation}

The bounds $0.216$ and $0.22$ of Lemma~\ref{lem:dd} below are less than $\frac14$, and a bound $\frac14$ is enough for the value $d_r=\frac12$ in \eqref{eq:signs}, because
$\lambda-\frac14\ge\frac12$. The margins $\frac14-0.216=0.034$ and $\frac14-0.22=0.03$ leave room for the errors that
arise when $g$ is replaced by polynomials in Section~\ref{sec:unitary} and by dilations of $g$ in
Section~\ref{sec:rates}.

\begin{lemma}\label{lem:dd}
Let $m\ge1$, and for $i\in\{0,1\}^m$ put $x_i=\sum_{j=1}^mM^{-j}i_j$ and $\zeta_i=e^{\ii x_i}$. Let $i\ne k$ be two
strings of level $r$. Then
\begin{gather}
 \bigl(1-\tfrac2M\bigr)M^{-r}\le\abs{x_i-x_k}\le\bigl(1+\tfrac2M\bigr)M^{-r},\qquad\abs{\zeta_i-\zeta_k}\ge\tfrac12M^{-r},\label{eq:dd1}\\
 \Bigl|\frac{g(\zeta_i)-g(\zeta_k)}{\zeta_i-\zeta_k}-\lambda\,(-1)^{r+1}\Bigr|\le0.216,\label{eq:dd2}\\
 \Bigl|\frac{g(\zeta_i)-g(\zeta_k)}{x_i-x_k}-\ii\,\lambda\,(-1)^{r+1}\Bigr|\le0.22 .\label{eq:dd3}
\end{gather}
\end{lemma}

\begin{proof}
Put $s=M^{-r}$ and $\lambda_r=\lambda\,(-1)^{r+1}$, so that $\abs{\lambda_r}=\lambda$.

\emph{Step~1: the distances \eqref{eq:dd1}.} The digits after the $r$th one contribute to $x_i-x_k$ at most
$\sum_{j>r}M^{-j}=s/(M-1)\le2s/M$ in absolute value, which gives the bounds for $\abs{x_i-x_k}$. Since
$\abs{e^{\ii a}-e^{\ii a'}}\ge\frac2\pi\abs{a-a'}$ for $\abs{a-a'}\le\pi$, we get
$\abs{\zeta_i-\zeta_k}\ge\frac2\pi(1-\frac2M)s\ge\frac12s$.

\emph{Step~2: the two points are close to $z_v$.} Let $v=(i_1,\dots,i_{r-1})$ be the common initial word of $i$ and $k$, and $z=z_v$. Then $s_v=s$ and $H(z)=\lambda_r$
by \eqref{eq:Hvalues}. The argument of $z$ is $x_v+\frac s2$, and $x_i-x_v-i_rs$ lies between $0$ and $s/(M-1)$. Hence
$\abs{x_i-x_v-\frac s2}\le\frac s2+\frac s{M-1}$ and
\begin{equation}\label{eq:near}
 \abs{\zeta_i-z}\le\bigl|\zeta_i-e^{\ii(x_v+s/2)}\bigr|+s\le2s,\qquad\text{and in the same way}\qquad\abs{\zeta_k-z}\le2s .
\end{equation}

\emph{Step~3: $H$ is close to $\lambda_r$ on the segments that end at $z_v$.} Let $\zeta$ be one of $\zeta_i$, $\zeta_k$,
and $w(u)=(1-u)\zeta+uz$ for $0<u\le1$. These points lie in $\D$, and
$\abs{w(u)}\le1-us$.

We estimate the pseudohyperbolic distance $\beta=\abs{w-z}/\abs{1-\overline zw}$ between $w=w(u)$ and
$z$. We have $1-\overline zw=(1-\abs z^2)+\overline z\,(z-w)$ and $1-\abs z^2\le2s$, and
$\abs{z-w}=(1-u)\abs{z-\zeta}\le2s$ by \eqref{eq:near}. Hence
\[
 1-\abs w^2\ge us,\qquad1-\abs z^2\ge s,\qquad\abs{1-\overline zw}\le(1-\abs z^2)+\abs{z-w}\le4s ,
\]
so that
\[
 1-\beta^2=\frac{(1-\abs w^2)(1-\abs z^2)}{\abs{1-\overline zw}^2}\ge\frac u{16}\qquad\text{and}\qquad1-\beta\ge\frac u{32}.
\]

The function $H$ is not constant, because it takes the values $\lambda$ and $-\lambda$, so $\abs H<1$ in $\D$. By the
Schwarz--Pick lemma \cite[Chapter~I, Section~1]{Garnett},
\[
 \abs{H(w)-H(z)}\le\beta\,\bigl|1-\overline{H(z)}H(w)\bigr|\le\beta\,\bigl(1-\lambda^2+\lambda\abs{H(w)-H(z)}\bigr).
\]
Since $H(z)=\lambda_r$ and $\beta\lambda\le\beta$, this gives
\begin{equation}\label{eq:SP}
 \abs{H(w(u))-\lambda_r}\le\frac{1-\lambda^2}{1-\beta}\le\frac{32\,(1-\lambda^2)}u\le\frac{64\cdot10^{-6}}u .
\end{equation}

We use \eqref{eq:SP} for $u\ge\frac1{100}$, where its right side is at most $0.0064$, and the bound
$\abs{H(w(u))-\lambda_r}\le2$ for $u<\frac1{100}$:
\begin{equation}\label{eq:mean}
 \int_0^1\abs{H(w(u))-\lambda_r}\,du\le\frac2{100}+0.0064\le0.027 .
\end{equation}

\emph{Step~4: proof of \eqref{eq:dd2}.} Since $g$ is continuous on the closed disc and $g'=H$ in $\D$, we have
\[
 g(z)-g(\zeta)=(z-\zeta)\int_0^1H(w(u))\,du .
\]
We apply this to $\zeta_k$ and to $\zeta_i$, with the segments $w_k(u)$ and $w_i(u)$, and subtract:
\[
 g(\zeta_i)-g(\zeta_k)-\lambda_r\,(\zeta_i-\zeta_k)
 =(z-\zeta_k)\int_0^1\bigl(H(w_k(u))-\lambda_r\bigr)du-(z-\zeta_i)\int_0^1\bigl(H(w_i(u))-\lambda_r\bigr)du .
\]
By \eqref{eq:mean}, \eqref{eq:near} and \eqref{eq:dd1}, the modulus of the right side is at most
$0.027\cdot4s\le0.027\cdot8\,\abs{\zeta_i-\zeta_k}$. This is \eqref{eq:dd2}.

\emph{Step~5: proof of \eqref{eq:dd3}.} The quotient $(\zeta_i-\zeta_k)/(x_i-x_k)$ is the mean value of $\ii e^{\ii a}$ over the numbers $a$ between $x_k$
and $x_i$, which lie in $[0,\frac2M]$. So it differs from $\ii$ by at most $\frac2M$, and its modulus is at most
$1$. Together with \eqref{eq:dd2},
\[
 \Bigl|\frac{g(\zeta_i)-g(\zeta_k)}{x_i-x_k}-\ii \lambda_r\Bigr|
 \le\Bigl|\frac{g(\zeta_i)-g(\zeta_k)}{\zeta_i-\zeta_k}-\lambda_r\Bigr|+\lambda\,\Bigl|\frac{\zeta_i-\zeta_k}{x_i-x_k}-\ii\Bigr|
 \le0.216+\frac2M\le0.22 .\qedhere
\]
\end{proof}

\section{Unitary operators and polynomials}\label{sec:unitary}

In the lower estimates of this section the pairs of unitary matrices are $U=e^{\ii X}$ and $V=e^{\ii Y}$, with $X$
and $Y$ as in Proposition~\ref{prop:pairs}, except for the pairs of $2\times2$ matrices at the end of the proof of
Theorem~\ref{thm:poly}.

\begin{lemma}\label{lem:exp}
Let $X$ and $Y$ be bounded self-adjoint operators on a Hilbert space. Then
$\norm{e^{\ii X}-e^{\ii Y}}\le\norm{X-Y}$.
\end{lemma}

\begin{proof}
The derivative of $u\mapsto e^{\ii uX}e^{\ii(1-u)Y}$ is
$e^{\ii uX}\,\ii(X-Y)\,e^{\ii(1-u)Y}$, an operator of norm $\norm{X-Y}$, and the difference
$e^{\ii X}-e^{\ii Y}$ is the integral of this derivative over $[0,1]$.
\end{proof}

\begin{proposition}\label{prop:circle}
Let $m\ge1$, let $x_i$ and $\zeta_i$, $i\in\{0,1\}^m$, be as in Lemma~\ref{lem:dd}, and let $X$ be the diagonal matrix
with the entries $x_i$. Let $h$ be a complex function on $\T$ such that
\begin{equation}\label{eq:hhyp}
 \Bigl|\frac{h(\zeta_i)-h(\zeta_k)}{x_i-x_k}-\ii\,\lambda\,(-1)^{r+1}\Bigr|\le\frac14\qquad\text{for all strings $i\ne k$ of level $r$.}
\end{equation}
Then for every $0<t\le\frac12M^{-m}$ there is a real orthogonal matrix $W$ such that the unitary matrices
$U=e^{\ii X}$ and $V=WUW^*$ satisfy
\[
 \norm{U-V}\le t\qquad\text{and}\qquad\norm{h(U)-h(V)}\ge\frac{tm}{16}.
\]
\end{proposition}

\begin{proof}
We apply Proposition~\ref{prop:pairs} to the function $\varphi(x)=h(e^{\ii x})$ on the set $\{x_i\}$, with
$\theta=-\ii$, $c_r=(1-\frac2M)M^{-r}$ and $d_r=\frac12$. The first part of \eqref{eq:hyp} holds by \eqref{eq:dd1}.
By \eqref{eq:hhyp}, the number $-\ii\,(\varphi(x_i)-\varphi(x_k))/(x_i-x_k)$ differs from $\lambda(-1)^{r+1}$ by at
most $\frac14$, so the second part of \eqref{eq:hyp} holds, because $\lambda-\frac14\ge\frac12$. Here
\[
 \kappa=\frac12\sum_{r=1}^m\frac{M^r}{1-2/M}\le\frac{M^m}{2\,(1-2/M)(1-1/M)}\le M^m ,
\]
so every $t\le\frac12M^{-m}$ is admissible.

Let $W=\exp(tK)$ and $Y=WXW^*$ be as in Proposition~\ref{prop:pairs}. Then
$V=WUW^*=e^{\ii Y}$, and $h(U)=\varphi(X)$, $h(V)=\varphi(Y)$. By \eqref{eq:pairs} and Lemma~\ref{lem:exp},
$\norm{U-V}\le\norm{X-Y}\le t$ and $\norm{h(U)-h(V)}\ge\frac t8\cdot\frac m2$.
\end{proof}

For a function $h$ that is continuous on the closed disc and analytic in $\D$, and for an integer $n\ge0$, the
Fej\'er mean of order $n$ is
\begin{align}
 \sigma_nh(z)&=\frac1{2\pi}\int_{-\pi}^{\pi}h(e^{\ii\vartheta}z)\,\Phi_n(\vartheta)\,d\vartheta,\label{eq:fejer}\\
 \Phi_n(\vartheta)&=\frac1{n+1}\Bigl|\sum_{j=0}^ne^{\ii j\vartheta}\Bigr|^2=\sum_{\abs j\le n}\Bigl(1-\frac{\abs j}{n+1}\Bigr)e^{\ii j\vartheta}.\notag
\end{align}
For such a function, $\norm h_{L^\infty}$ is the maximum of $\abs h$ on the closed disc.

\begin{lemma}\label{lem:fejer}
Let $h$ be continuous on the closed unit disc and analytic in $\D$, with $\abs{h(z)-h(z')}\le L\abs{z-z'}$ for all $z$,
$z'$ of the closed disc. Then $\sigma_nh$ is a polynomial of degree at most $n$, and on the closed disc
\[
 \abs{\sigma_nh}\le\norm h_{L^\infty},\qquad\abs{(\sigma_nh)'}\le L,\qquad
 \abs{\sigma_nh-h}\le\frac{4L\,(1+\log(n+1))}{n+1}.
\]
\end{lemma}

\begin{proof}
The kernel $\Phi_n$ is nonnegative and $\frac1{2\pi}\int_{-\pi}^\pi\Phi_n=1$. If $h(z)=\sum_{l\ge0}\hat h(l)z^l$ in $\D$, then
\eqref{eq:fejer} gives $\sigma_nh(z)=\sum_{l=0}^n(1-\frac l{n+1})\hat h(l)z^l$ for $z\in\D$, and then on the closed disc by
continuity. The first two bounds hold because $\sigma_nh$ is an average of the functions $z\mapsto h(e^{\ii\vartheta}z)$,
each of which has the sup norm $\norm h_{L^\infty}$ and the Lipschitz constant $L$.

For the third bound, $\abs{h(e^{\ii\vartheta}z)-h(z)}\le L\abs\vartheta$. Since
$\Phi_n(\vartheta)=\sin^2\frac{(n+1)\vartheta}2\big/\bigl((n+1)\sin^2\frac\vartheta2\bigr)$ and
$\sin\frac\vartheta2\ge\frac\vartheta\pi$ for $0\le\vartheta\le\pi$,
we have $\Phi_n(\vartheta)\le\min\bigl(n+1,\pi^2/((n+1)\vartheta^2)\bigr)$ for $0<\abs\vartheta\le\pi$. Therefore
\begin{align*}
 \abs{\sigma_nh(z)-h(z)}&\le\frac L\pi\Bigl(\int_0^{1/(n+1)}(n+1)\,\vartheta\,d\vartheta+\int_{1/(n+1)}^{\pi}\frac{\pi^2}{(n+1)\,\vartheta}\,d\vartheta\Bigr)\\
 &=\frac L{n+1}\Bigl(\frac1{2\pi}+\pi\log\pi+\pi\log(n+1)\Bigr),
\end{align*}
and $\frac1{2\pi}+\pi\log\pi\le4$.
\end{proof}

Hankel operators enter the perturbation theory of unitary
and self-adjoint operators through the work of Peller~\cite{Peller85}. The proof of Proposition~\ref{prop:upper} below also uses a Hankel matrix,
the matrix $(b_{j+k})$ of the coefficients $b_l$ of $p'$, whose norm is at most the maximum of $\abs{p'}$.

\begin{proposition}\label{prop:upper}
Let $p$ be a polynomial of degree at most $n$, where $n\ge1$, and let $U$, $V$ be unitary operators on a
Hilbert space. Then
\begin{equation}\label{eq:upper}
\begin{aligned}
 \norm{p(U)-p(V)}&\le\Bigl(\sum_{j=0}^{n-1}\frac1{2j+1}\Bigr)\max_{\abs z=1}\abs{p'(z)}\;\norm{U-V}\\
 &\le\Bigl(1+\frac12\log(2n-1)\Bigr)\max_{\abs z=1}\abs{p'(z)}\;\norm{U-V} .
\end{aligned}
\end{equation}
\end{proposition}

\begin{proof}
Let $p(z)=\sum_{l=0}^n\hat p(l)z^l$ and $p'(z)=\sum_{l\ge0}b_lz^l$, so that $b_l=(l+1)\hat p(l+1)$ for $l<n$ and $b_l=0$ for
$l\ge n$. Since $U^l-V^l=\sum_{j+k=l-1}U^j(U-V)V^k$ for $l\ge1$ and $\hat p(j+k+1)=b_{j+k}\int_0^1s^{j+k}\,ds$,
\begin{equation}\label{eq:hankelid}
 p(U)-p(V)=\sum_{j,k\ge0}\hat p(j+k+1)\,U^j(U-V)V^k=\int_0^1\sum_{j,k=0}^{n-1}b_{j+k}\,(sU)^j\,(U-V)\,(sV)^k\,ds .
\end{equation}

Let $\mathcal H$ be the Hilbert space on which $U$ and $V$ act, and let $\Gamma$ be the $n\times n$ matrix with the
entries $b_{j+k}$, $0\le j,k<n$. For vectors $u,w\in\C^n$,
\[
 \langle\Gamma u,w\rangle=\sum_{j,k=0}^{n-1}b_{j+k}\,u_k\,\overline{w_j}
 =\frac1{2\pi}\int_{-\pi}^{\pi}p'(e^{\ii\vartheta})\Bigl(\sum_{k}u_ke^{-\ii k\vartheta}\Bigr)\Bigl(\sum_{j}\overline{w_j}e^{-\ii j\vartheta}\Bigr)d\vartheta ,
\]
and the Cauchy--Schwarz inequality gives $\norm\Gamma\le\max_{\abs z=1}\abs{p'(z)}$.

Fix $s\in[0,1]$. Let $\Psi_s$ map $y\in\mathcal H$ to the element $((sV)^ky)_{0\le k<n}$ of the orthogonal sum
$\mathcal H^n$ of $n$ copies of $\mathcal H$, and let $\Theta_s$ map $(y_j)_{0\le j<n}\in\mathcal H^n$ to
$\sum_j(sU)^jy_j$. Since $U$ and $V$ are unitary, $\norm{\Psi_s}^2=\sum_{k<n}s^{2k}$ and
$\norm{\Theta_s}^2\le\sum_{j<n}s^{2j}$.

The operator on $\mathcal H^n$ that maps $(y_k)$ to
$\bigl(\sum_kb_{j+k}(U-V)y_k\bigr)_j$ is $\Gamma\otimes(U-V)$ on $\C^n\otimes\mathcal H=\mathcal H^n$, so it has the norm
$\norm\Gamma\,\norm{U-V}$, and the integrand in \eqref{eq:hankelid}
is the product of $\Theta_s$, this operator and $\Psi_s$.

Hence the norm of the integrand is at most
$\norm\Gamma\,\norm{U-V}\sum_{j<n}s^{2j}$, and integration over $s$ gives the first inequality in \eqref{eq:upper}.
The second one follows from $\sum_{j=1}^{n-1}\frac1{2j+1}\le\int_0^{n-1}\frac{dx}{2x+1}$.
\end{proof}

\begin{proposition}\label{prop:upperlip}
Let $h$ be continuous on the closed unit disc and analytic in $\D$, with $\abs{h(z)-h(z')}\le L\abs{z-z'}$ for all $z$,
$z'$ of the closed disc. Let $0<\delta\le1$, and let $U$, $V$ be unitary operators on a Hilbert space with
$\norm{U-V}\le\delta$. Then
\[
 \norm{h(U)-h(V)}\le10\,L\,\delta\Bigl(1+\log\frac1\delta\Bigr).
\]
\end{proposition}

\begin{proof}
Let $n$ be the integer with $\frac1\delta\le n<\frac1\delta+1$. By Lemma~\ref{lem:fejer} and
Proposition~\ref{prop:upper},
\begin{align*}
 \norm{h(U)-h(V)}&\le\norm{\sigma_nh(U)-\sigma_nh(V)}+2\max_{\abs z=1}\abs{h-\sigma_nh}\\
 &\le\Bigl(1+\frac12\log(2n-1)\Bigr)L\,\delta+\frac{8L\,(1+\log(n+1))}{n+1}.
\end{align*}

Here $2n-1\le\frac4\delta$, so the first term is at most $(1+\log2+\frac12\log\frac1\delta)L\delta$. The function
$x\mapsto(1+\log x)/x$ decreases on $[1,\infty)$ and $n+1\ge\frac1\delta$, so the second term is at most
$8L\delta(1+\log\frac1\delta)$. Since $1+\log2\le2$, the sum of the two terms is at most
$10L\delta(1+\log\frac1\delta)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:unitary}]
Let $g$ be the function \eqref{eq:g}. It is continuous on the closed disc and analytic in $\D$, and \eqref{eq:gnorms}
holds. The upper estimate in \eqref{eq:unitary} is Proposition~\ref{prop:upperlip} with $h=g$ and $L=1$.

For the lower estimate, let first $0<\delta\le\frac1{2M}$, and let $m\ge1$ be the integer with
$M^m\le\frac1{2\delta}<M^{m+1}$. By \eqref{eq:dd3}, the function $h=g$ satisfies \eqref{eq:hhyp}, and
Proposition~\ref{prop:circle} with $t=\delta$ gives conjugate unitary matrices $U$, $V$ with
\[
 \norm{U-V}\le\delta\qquad\text{and}\qquad\norm{g(U)-g(V)}\ge\frac{\delta m}{16}.
\]

We compare $m$ with $1+\log\frac1\delta$. If $\log\frac1\delta\le2\log(2M)$, then
$1+\log\frac1\delta\le4\log M\le4m\log M$. Otherwise
\[
 m>\frac{\log\frac1\delta-\log(2M)}{\log M}\ge\frac{\log\frac1\delta}{2\log M},
\]
and again $1+\log\frac1\delta\le2\log\frac1\delta\le4m\log M$. So the lower estimate holds for $\delta\le\frac1{2M}$
with the constant $1/(64\log M)$.

For $\frac1{2M}<\delta\le1$ we use the pair constructed for $\frac1{2M}$, for which
$\norm{g(U)-g(V)}\ge\frac1{32M}$, together with $\delta(1+\log\frac1\delta)\le1$. So \eqref{eq:unitary} holds with
$c=\frac1{32M}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:poly}]
The upper estimate \eqref{eq:polyupper} is Proposition~\ref{prop:upper}. For the lower estimate we distinguish two ranges
of $n$.

\emph{The case $n\ge M^2$.} Let $m\ge1$ be the integer with $M^{2m}\le n<M^{2m+2}$, and let
\[
 p(z)=\frac{\sigma_{n-1}g(z)+n^{-2}z^n}{1+n^{-1}} .
\]

The polynomial $\sigma_{n-1}g$ has degree at most $n-1$, so $p$ has degree $n$. By Lemma~\ref{lem:fejer} and
\eqref{eq:gnorms}, on the closed disc
\[
 \abs p\le\frac{1+n^{-2}}{1+n^{-1}}\le1,\qquad\abs{p'}\le\frac{1+n^{-1}}{1+n^{-1}}=1,\qquad
 \abs{p-g}\le\abs{\sigma_{n-1}g-g}+\frac1{n^2}+\frac1n\le\frac{6\,(1+\log n)}n .
\]
For the third bound, $(1+n^{-1})(p-g)=(\sigma_{n-1}g-g)+n^{-2}z^n-n^{-1}g$ and $\abs g\le1$, and
$\abs{\sigma_{n-1}g-g}\le4\,(1+\log n)/n$ by Lemma~\ref{lem:fejer} with $n-1$ in place of $n$ and $L=1$.

Let $x_i$ and $\zeta_i$, $i\in\{0,1\}^m$, be as in Lemma~\ref{lem:dd}, and let $i\ne k$ be strings of level $r$. By
\eqref{eq:dd1} and by $M^m\le\sqrt n$,
\[
 \Bigl|\frac{p(\zeta_i)-p(\zeta_k)}{x_i-x_k}-\frac{g(\zeta_i)-g(\zeta_k)}{x_i-x_k}\Bigr|
 \le\frac{12\,(1+\log n)}{n\,(1-\frac2M)M^{-m}}\le\frac{13\,(1+\log n)}{\sqrt n}\le\frac1{100},
\]
because $(1+\log n)/\sqrt n$ decreases for $n\ge3$ and $n\ge10^{48}$.

With \eqref{eq:dd3} this gives \eqref{eq:hhyp} for
$h=p$. Proposition~\ref{prop:circle} with $t=\frac12M^{-m}$ gives conjugate unitary matrices $U$ and $V$ with
\[
 \norm{p(U)-p(V)}\ge\frac{tm}{16}\ge\frac m{16}\,\norm{U-V},
\]
and $U\ne V$ because the left side is positive.

In the same way $\abs{\zeta_i-\zeta_k}\ge\frac12M^{-m}$ and
\eqref{eq:dd2} give
\[
 \Bigl|\frac{p(\zeta_i)-p(\zeta_k)}{\zeta_i-\zeta_k}-\lambda\,(-1)^{r+1}\Bigr|\le0.216+\frac{24\,(1+\log n)}{\sqrt n}\le\frac14 .
\]
So \eqref{eq:signs} holds for $D_{ik}=(p(\zeta_i)-p(\zeta_k))/(\zeta_i-\zeta_k)$ with $\theta=1$ and $d_r=\frac12$, and by
Lemma~\ref{lem:test} the matrix with the entries $(A-\gamma I)_{ik}D_{ik}$ has norm at least $\frac m8$.

Since
$A-\gamma I$ has zero diagonal and $\norm{A-\gamma I}\le\frac34<1$ by Lemma~\ref{lem:A}(b), the Schur multiplier norm of
$(D_{ik})$ on the set $\Lambda=\{\zeta_i\}$ is at least $\frac m8$. The set $\Lambda$ has $2^m\le n$ points, and their
mutual distances are at least $\frac12M^{-m}\ge\frac12n^{-1/2}$.

It remains to compare $m$ with $\log n$. We have $m>\frac{\log n}{2\log M}-1$. If $n\ge M^4$ this is at least
$\frac{\log n}{4\log M}$, and if $M^2\le n<M^4$ then $m\ge1>\frac{\log n}{4\log M}$.

\emph{The case $2\le n<M^2$.} Let $p(z)=z^n/n$, so that $\abs p\le1$ and $\abs{p'}\le1$ on the closed disc.

For
$\vartheta>0$ the diagonal unitary matrices with the entries $(1,e^{\ii \vartheta})$ and $(e^{\ii \vartheta},1)$ are
conjugate by a permutation matrix, their difference has norm $\abs{e^{\ii \vartheta}-1}$, and their images under $p$
differ by $\abs{e^{\ii n\vartheta}-1}/n$ in norm. For $\vartheta=\frac1n$ the quotient of the second number by the first is
$\sin\frac12\big/\bigl(n\sin\frac1{2n}\bigr)\ge2\sin\frac12>\frac12$, because $\sin x\le x$ for $x\ge0$. It is the modulus of
the divided difference of $p$ at the points $1$ and $e^{\ii \vartheta}$, which is the Schur multiplier norm for the set
$\Lambda=\{1,e^{\ii \vartheta}\}$, because the norm of a $2\times2$ matrix with zero diagonal is the larger of the moduli
of its two entries. So for $\vartheta=\frac1n$ both lower estimates hold with the factor $\frac12$, and
$\frac12>\frac{\log n}{4\log M}$.

In both cases \eqref{eq:polylower} and \eqref{eq:polyschur} hold with $c=1/(64\log M)$.
\end{proof}

The function $g$ of Theorem~\ref{thm:unitary} itself satisfies an estimate like \eqref{eq:polyschur},
on sets that do not depend on a degree. By \eqref{eq:dd2}, the quotients
$D_{ik}=(g(\zeta_i)-g(\zeta_k))/(\zeta_i-\zeta_k)$ satisfy \eqref{eq:signs} with $\theta=1$ and
$d_r=\frac12$. So Lemma~\ref{lem:test} shows, as in the proof above, that for every $m\ge1$ the Schur multiplier norm of
the divided differences of $g$ on the set of the $2^m$ points $\zeta_i$ of Lemma~\ref{lem:dd}, whose mutual distances
are at least $\frac12M^{-m}$, is at least $\frac m8$.

\section{Functions with a continuous derivative}\label{sec:rates}

Let $g$ be the function \eqref{eq:g}. For $l\ge1$ put
\begin{equation}\label{eq:gm}
 \rho_l=1-\frac{M^{-l}}{1000},\qquad g_l(z)=\frac{g(\rho_lz)}{\rho_l}\qquad(\abs z<1/\rho_l).
\end{equation}
The function $g_l$ is analytic in a neighbourhood of the closed unit disc, and $\abs{g_l}\le1$, $\abs{g_l'}\le1$ on the
closed disc, because $\abs{g(z)}\le\abs z$ by \eqref{eq:gnorms} and $g_l'(z)=H(\rho_lz)$.

The dilation by $\rho_l$ keeps
the alternation of the divided differences at the levels $r\le l$ and removes it at the levels $r>l$.

\begin{lemma}\label{lem:levels}
Let $m\ge1$ and $l\ge1$. Let $x_i=\sum_{j=1}^mM^{-j}i_j$ for $i\in\{0,1\}^m$, let $A$ be the matrix \eqref{eq:A} of size
$N=2^m$, and let
\[
 D^{(l)}_{ik}=\frac{g_l(e^{\ii x_i})-g_l(e^{\ii x_k})}{x_i-x_k}\qquad(i\ne k).
\]
Then
\begin{equation}\label{eq:levels}
 \im\Bigl(\frac1N\sum_i\sum_{k\ne i}A_{ik}\,D^{(l)}_{ik}\Bigr)\ge\frac18\min(m,l)-1 .
\end{equation}
\end{lemma}

\begin{proof}
Fix a string $i$. For $1\le r\le m$ let $L_r$ be the sum of $A_{ik}D^{(l)}_{ik}$ over the $N/2^r$ strings $k$ with
$r(i,k)=r$. It suffices to show that $\im L_r\ge\frac18$ for $r\le\min(m,l)$, and that
$\bigl|\sum_{l<r\le m}L_r\bigr|\le1$.

\emph{Levels $r\le l$.} For $\abs z\le1$, by \eqref{eq:gnorms},
\[
 \abs{g_l(z)-g(z)}\le\abs{g(\rho_lz)-g(z)}+\Bigl(\frac1{\rho_l}-1\Bigr)\abs{g(\rho_lz)}\le(1-\rho_l)+(1-\rho_l)=2\,(1-\rho_l).
\]
For a string $k$ with $r(i,k)=r\le l$, the first part of \eqref{eq:dd1} gives
\[
 \Bigl|D^{(l)}_{ik}-\frac{g(e^{\ii x_i})-g(e^{\ii x_k})}{x_i-x_k}\Bigr|
 \le\frac{4\,(1-\rho_l)}{(1-\frac2M)\,M^{-r}}\le\frac{M^{r-l}}{200}\le\frac1{200}.
\]

By \eqref{eq:dd3}, the number $D^{(l)}_{ik}$ differs from $\ii\lambda(-1)^{r+1}$ by at most $0.22+0.005$, so that
$(-1)^{r+1}\im D^{(l)}_{ik}\ge\lambda-0.225\ge\frac12$. By \eqref{eq:Aik} we have
$(-1)^{r+1}A_{ik}=\abs{A_{ik}}\ge2^r/(4N)$. Hence
\[
 \im L_r\ge\frac N{2^r}\cdot\frac{2^r}{4N}\cdot\frac12=\frac18 .
\]

\emph{Levels $r>l$.} The function $H$ maps $\D$ into the closed unit disc, so Cauchy's estimate on the disc of radius
$1-\abs z$ about $z$ gives $\abs{H'(z)}\le1/(1-\abs z)$ for $z\in\D$. Hence
$\abs{g_l''(z)}=\rho_l\abs{H'(\rho_lz)}\le1/(1-\rho_l)$ for $\abs z\le1$.

The function $\varphi_l(x)=g_l(e^{\ii x})$ has
$\varphi_l'(x)=\ii e^{\ii x}g_l'(e^{\ii x})$ and
$\varphi_l''(x)=-e^{\ii x}g_l'(e^{\ii x})-e^{2\ii x}g_l''(e^{\ii x})$, so that
\[
 \abs{\varphi_l'}\le1,\qquad\abs{\varphi_l''}\le1+1000\,M^l\le1001\,M^l .
\]

For a string $k$ with $r(i,k)=r$, Taylor's formula and \eqref{eq:dd1} give
\[
 \bigl|D^{(l)}_{ik}-\varphi_l'(x_i)\bigr|\le\tfrac12\cdot1001\,M^l\,\abs{x_k-x_i}\le502\,M^{l-r}.
\]

By \eqref{eq:Aik}, the sum of $A_{ik}$ over the strings $k$ with $r(i,k)=r$ is
\[
 \frac N{2^r}\cdot\frac{1-(-2)^r}{3N}=\frac{2^{-r}-(-1)^r}3 ,
\]
and the sum of $\abs{A_{ik}}$ over these strings is at most $\frac12$. Therefore
\[
 \Bigl|\sum_{l<r\le m}L_r\Bigr|
 \le\abs{\varphi_l'(x_i)}\,\Bigl|\sum_{l<r\le m}\frac{2^{-r}-(-1)^r}3\Bigr|+\frac12\sum_{r>l}502\,M^{l-r}
 \le\frac13\Bigl(\frac12+1\Bigr)+\frac{251}{M-1}\le1 ,
\]
because the sums of $(-1)^r$ over consecutive integers $r$ are $0$, $1$ or $-1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rates}]
\emph{Part \textup{(a)}.} Let $F$ and $F'$ be continuous on the closed disc and analytic in $\D$, and let
$\beta>0$. The Fej\'er means of $F'$ converge to $F'$ uniformly on the closed disc, so there is a polynomial $Q$
with $Q(0)=F(0)$ and $\abs{F'-Q'}\le\beta$ on the closed disc. Let $n\ge1$ be at least the degree of $Q$. The
function $F-Q$ has the Lipschitz constant $\beta$ on the closed disc.

For unitary operators $U$, $V$ with
$\norm{U-V}\le\delta\le1$, Propositions~\ref{prop:upper} and~\ref{prop:upperlip} give, because
$\frac12\log(2n-1)\le\log n$,
\begin{align*}
 \norm{F(U)-F(V)}&\le\norm{Q(U)-Q(V)}+\norm{(F-Q)(U)-(F-Q)(V)}\\
 &\le(1+\log n)\,\max_{\abs z=1}\abs{Q'}\;\delta+10\,\beta\,\delta\Bigl(1+\log\frac1\delta\Bigr).
\end{align*}
Hence $\limsup_{\delta\to0}\Omega_{F,\T}(\delta)\big/\bigl(\delta\log\frac1\delta\bigr)\le10\,\beta$ for every
$\beta>0$.

\emph{Part \textup{(b)}: the function.} Let $\eta$ be as in the statement. For $l\ge1$ put
\[
 \tau_l=\sup_{0<t\le M^{-l}}\frac{\eta(t)}{t\log(2/t)},\qquad
 \varepsilon_l=\min\bigl(1,\max\bigl(l^{-1/2},\,128\,(\log M)\,\tau_l\bigr)\bigr).
\]
The numbers $\tau_l$ are finite, they do not increase with $l$, and they tend to $0$, by the hypothesis on $\eta$. So
$1=\varepsilon_1\ge\varepsilon_2\ge\cdots$ and $\varepsilon_l\to0$.

With the functions $g_l$ of \eqref{eq:gm} we put
\begin{equation}\label{eq:F}
 F(z)=\sum_{l\ge1}(\varepsilon_l-\varepsilon_{l+1})\,g_l(z)\qquad(\abs z\le1).
\end{equation}
The coefficients are nonnegative and their sum is $\varepsilon_1=1$. Since $\abs{g_l}\le1$ and $\abs{g_l'}\le1$ on the
closed disc, the series \eqref{eq:F} and the series of the derivatives converge uniformly there. So $F$ and $F'$ are
continuous on the closed disc and analytic in $\D$, and $\abs F\le1$, $\abs{F'}\le1$.

\emph{Part \textup{(b)}: the commutator.} Let $m\ge1$, let $x_i$, $i\in\{0,1\}^m$, and $A$ be as in
Lemma~\ref{lem:levels}, let $X$ be the diagonal matrix with the entries $x_i$, and let $K$ be the matrix \eqref{eq:K}.
For the function $\varphi(x)=F(e^{\ii x})$, formula \eqref{eq:comm} and Lemma~\ref{lem:levels} give, with the unit
vector $e$ all of whose coordinates are $N^{-1/2}$,
\begin{align*}
 \im\langle[K,\varphi(X)]e,e\rangle
 &=\sum_{l\ge1}(\varepsilon_l-\varepsilon_{l+1})\im\Bigl(\frac1N\sum_i\sum_{k\ne i}A_{ik}D^{(l)}_{ik}\Bigr)\\
 &\ge\sum_{l\ge1}(\varepsilon_l-\varepsilon_{l+1})\Bigl(\frac{\min(m,l)}8-1\Bigr)
 =\frac18\sum_{j=1}^m\varepsilon_j-\varepsilon_1\ge\frac{m\,\varepsilon_m}8-1 .
\end{align*}
Here we used $\sum_{l\ge1}(\varepsilon_l-\varepsilon_{l+1})\min(m,l)=\sum_{j=1}^m\sum_{l\ge j}(\varepsilon_l-\varepsilon_{l+1})
=\sum_{j=1}^m\varepsilon_j$. So
\begin{equation}\label{eq:commF}
 \im\langle[K,\varphi(X)]e,e\rangle\ge\frac{m\,\varepsilon_m}8-1\qquad\text{and}\qquad
 \norm{[K,\varphi(X)]}\ge\frac{m\,\varepsilon_m}8-1 .
\end{equation}

\emph{Part \textup{(b)}: the pairs.} Let $0<\delta\le\frac1{2M}$, and let $m\ge1$ be the integer with
$M^m\le\frac1{2\delta}<M^{m+1}$. By \eqref{eq:dd1}, the first part of \eqref{eq:hyp} holds with
$c_r=(1-\frac2M)M^{-r}$, and the first part of the proof of Proposition~\ref{prop:pairs} gives $\norm K\le M^m$, as in
the proof of Proposition~\ref{prop:circle}.

Let $W=\exp(\delta K)$ and $Y=WXW^*$. By Lemma~\ref{lem:conj}, by
\eqref{eq:commX} and by Lemma~\ref{lem:A}(b), $\norm{X-Y}\le\delta$, and by \eqref{eq:lower} with $T=\varphi(X)$, where $\delta\norm K\le\delta M^m\le\frac12$, and by \eqref{eq:commF}
\[
 \norm{\varphi(X)-\varphi(Y)}\ge\delta\,(1-\delta\norm K)\,\norm{[K,\varphi(X)]}\ge\frac\delta2\Bigl(\frac{m\,\varepsilon_m}8-1\Bigr).
\]

The unitary matrices $U=e^{\ii X}$ and $V=e^{\ii Y}=WUW^*$ satisfy $\norm{U-V}\le\delta$ by
Lemma~\ref{lem:exp}, and $F(U)=\varphi(X)$, $F(V)=\varphi(Y)$. Hence
\begin{equation}\label{eq:OmegaF}
 \Omega_{F,\T}(\delta)\ge\delta\Bigl(\frac{m\,\varepsilon_m}{16}-\frac12\Bigr).
\end{equation}

\emph{Part \textup{(b)}: comparison with $\eta$.} Choose $m_0\ge256$ such that $128(\log M)\tau_{m_0}<1$, and let
$0<\delta\le\delta_0=\frac12M^{-m_0}$, so that $m\ge m_0$. Then $m\,\varepsilon_m\ge\sqrt m\ge16$, and the right side of
\eqref{eq:OmegaF} is at least $\delta m\varepsilon_m/32$. We have
\[
 128\,(\log M)\,\tau_m\le128\,(\log M)\,\tau_{m_0}<1,\qquad\text{so that}\qquad\varepsilon_m\ge128\,(\log M)\,\tau_m ,
\]
and $\delta\le M^{-m}$ gives $\tau_m\ge\eta(\delta)/(\delta\log\frac2\delta)$. Finally
$\log\frac2\delta<\log4+(m+1)\log M\le3m\log M$. Together,
\begin{equation}\label{eq:compare}
 \frac{\delta\,m\,\varepsilon_m}{32}\ge\frac{\delta\,m}{32}\cdot128\,(\log M)\,\frac{\eta(\delta)}{\delta\log(2/\delta)}
 \ge\frac{4\,m\log M}{3\,m\log M}\,\eta(\delta)\ge\eta(\delta)\qquad\text{for }0<\delta\le\delta_0 .
\end{equation}

So $\Omega_{F,\T}(\delta)\ge\eta(\delta)$ for $0<\delta\le\delta_0$, which is the second assertion of part~(b). For
the first one, $\Omega_{F,\T}$ is nondecreasing and $\Omega_{F,\T}(\delta_0)>0$ by \eqref{eq:OmegaF}, and the
continuous function $\eta$ is bounded on $[\delta_0,2]$. So there is a number $C\ge1$ with
$C\,\Omega_{F,\T}(\delta)\ge\eta(\delta)$ for all $\delta\in(0,2]$, and the function $C F$ has the required
property.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:real}]
\emph{Part \textup{(a)}.} We use a classical estimate: a function $\psi$ of class $C^\infty$ with compact support
satisfies
$\norm{\psi(X)-\psi(Y)}\le c(\psi)\norm{X-Y}$ for all bounded self-adjoint operators $X$, $Y$, where
$c(\psi)=\frac1{2\pi}\int_\R\abs{u}\,\abs{\widehat\psi(u)}\,du$ and $\widehat\psi$ is the Fourier transform. This
follows from $\psi(X)=\frac1{2\pi}\int_\R\widehat\psi(u)e^{\ii uX}du$ and Lemma~\ref{lem:exp}.

Let $f$ be of class $C^1$ with compact support and $\varepsilon>0$. Since $f$ and $f'$ are uniformly continuous, the
convolution $f_\varepsilon$ of $f$ with a suitable function of class $C^\infty$ has compact support and satisfies
$\norm{f-f_\varepsilon}_{L^\infty}\le\varepsilon$ and $\norm{f'-f_\varepsilon'}_{L^\infty}\le\varepsilon$. By
\eqref{eq:AP} applied to $(f-f_\varepsilon)/\varepsilon$,
\[
 \Omega_f(\delta)\le c(f_\varepsilon)\,\delta+\mathrm{const}\cdot\varepsilon\,\delta\Bigl(1+\log\frac1\delta\Bigr)\qquad(0<\delta\le1),
\]
where $\mathrm{const}$ is the constant of \eqref{eq:AP} and does not depend on $\varepsilon$. Part~(a) follows as in
the proof of Theorem~\ref{thm:rates}.

\emph{Part \textup{(b)}.} Let $F$, $\varepsilon_l$, $m_0$ and $\delta_0$ be as in the proof of
Theorem~\ref{thm:rates}(b), for the function $\eta$ extended to $(0,2]$ by $\eta(\delta)=\eta(1)$ for $\delta>1$. Let
$\chi$ be a real function of class $C^\infty$ with compact support that equals $1$ on $[0,1]$, and put
\[
 f_0(x)=\chi(x)\,\im F(e^{\ii x}).
\]
Then $f_0$ is real and has compact support.

It is of class $C^1$. For $0<u<1$ the function $x\mapsto F(ue^{\ii x})$ has the derivative
$\ii ue^{\ii x}F'(ue^{\ii x})$, and both converge uniformly as $u\to1$, because $F$ and $F'$ are continuous on the
closed disc. So the function $x\mapsto F(e^{\ii x})$ has the continuous derivative $\ii e^{\ii x}F'(e^{\ii x})$.

In the proof of
Theorem~\ref{thm:rates}(b) the numbers $x_i$
lie in $[0,\frac2M]$, where $f_0=\im\varphi$, and the matrices $K$ and $A$ are real. So by \eqref{eq:comm} and
\eqref{eq:commF}
\[
 \langle[K,f_0(X)]e,e\rangle=\im\langle[K,\varphi(X)]e,e\rangle\ge\frac{m\,\varepsilon_m}8-1 .
\]

Let $0<\delta\le\delta_0$, and let $m$, $W$ and $Y=WXW^*$ be as in that proof. The real symmetric matrices $X$ and $Y$
are conjugate, their eigenvalues lie in $[0,\frac2M]$, and $\norm{X-Y}\le\delta$. By \eqref{eq:lower} with $T=f_0(X)$, where
$\delta\norm K\le\frac12$, by the last display, by $m\,\varepsilon_m\ge16$ and by \eqref{eq:compare},
\[
 \norm{f_0(X)-f_0(Y)}\ge\frac\delta2\Bigl(\frac{m\,\varepsilon_m}8-1\Bigr)\ge\frac{\delta\,m\,\varepsilon_m}{32}\ge\eta(\delta).
\]

For $\delta_0<\delta\le1$ the pair constructed for $\delta_0$ satisfies $\norm{X-Y}\le\delta$ and
$\norm{f_0(X)-f_0(Y)}>0$, and $\eta$ is bounded on $[\delta_0,1]$. So there is a number $C\ge1$ such that the
function $f=C f_0$ has the required property for every $\delta\in(0,1]$.
\end{proof}

\end{document}